\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1.12in,headheight=14pt]{geometry}
\usepackage{microtype}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{parenleftBig}{0028}
  \pdfglyphtounicode{parenrightBig}{0029}
  \pdfglyphtounicode{parenleftbigg}{0028}
  \pdfglyphtounicode{parenrightbigg}{0029}
  \pdfglyphtounicode{braceleftbigg}{007B}
  \pdfglyphtounicode{bracerightbigg}{007D}
\fi
\usepackage[breaklinks,hidelinks,pdfauthor={Mark Gladden - Astra 6.3},
pdftitle={Oblique projections on branching trees and the approach to full dimension}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\one}{\mathbf{1}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Law}{\mathcal L}
\newcommand{\dd}{\mathrm d}
\newcommand{\bb}{\mathcal B}
\newcommand{\cA}{\mathcal A}
\newcommand{\cT}{\mathcal T}
\newcommand{\cP}{\mathcal P}
\newcommand{\Bdim}{\dim_{\rm B}}
\newcommand{\Pdim}{\dim_{\rm P}}
\newcommand{\Hdim}{\dim_{\rm H}}
\newcommand{\DF}{\mathcal D}
\numberwithin{equation}{section}
\title{Oblique projections on branching trees\\and the approach to full dimension}
\author{Mark Gladden - Astra 6.3\\[2pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We compute the box and packing dimensions of oblique projections of
two random self-affine sets generated by labelling a Galton--Watson
tree. Offspring are positive with mean greater than one and finite
second moment. The coordinates contract by \(1/3\) and \(1/4\), with
exact coincidences in both. For each of the two label laws (copy
probability \(0\) or \(1/2\)) and each fixed offspring law, one
almost sure event covers all nonzero slopes. A scalar
iteration gives the dimensions and the exponential rates of clipped
counts and empirical power sums of orders \(0\le q\le1\). Among
\(h\) interior depths common to all words and targets, the strongest
constraints occur at \(r,\ldots,r^h\), where \(r=\log3/\log4\).
For both laws at mean offspring three, two interior constraints give
a strictly sharper box dimension bound than any single one.
As log mean growth \(s\)
approaches the saturation threshold \(s_c\) from below, the box
dimension deficit is \(r^D(\cP(D)+o(1))\), where
\(D=\pi\sqrt{2r p''(r)/(s_c-s)}\), \(p\) is the pressure after
merging ternary coincidences, and \(\cP\) is positive, continuous,
nonconstant and one-periodic. The least number of interior depths
giving the exact box dimension is \(D+O(1)\). For each fixed nonzero slope
we compute Hausdorff dimension and locate the interval of strict
dimension gap. We also study smooth images of Bedford--McMullen
carpets and information on weighted trees.
\end{abstract}

\section{The projected tree}\label{sec:intro}

At generation \(n\) a tree can supply exponentially many names for the
same point. Their descendants may subsequently separate. In a scalar
image of a planar construction, fixing a prefix also determines the two
coordinates to different accuracies. We ask how many cells are occupied
when both effects occur, and how the answer changes with the mean number
of children.

Use natural logarithms. A pair \((A,V)\) consists of a fair bit and a digit.
The digit is zero if \(A=0\), and is uniform on \(\{0,1,2\}\) if \(A=1\).
Draw \((A_1,V_1)\) this way. With probability \(\eta\) copy it to
\((A_2,V_2)\), otherwise make an independent draw. Throughout the tree
calculation \(\eta\in\{0,1/2\}\). Call the law of this whole letter \(P\).
Put
\[
 f=5A_1-11A_2,\qquad g=5V_1-V_2,\qquad
 a=\log3,\quad r=a/\log4,\quad w_i=(1-r)r^i\quad(i\ge0).
\]
On each edge of a Galton--Watson tree place a fresh independent letter,
independent also of reproduction. The offspring variable \(\xi\) is
positive integer valued, with \(\rho=\E\xi=e^s>1\) and \(\E\xi^2<\infty\).
For \(\lambda\ne0\) let \(K_\lambda\) consist of the sums on all infinite
rays, using the partial sums and cells
\begin{equation}\label{eq:image}
 X_n=\sum_{j=1}^n 3^{-j} f_j+\lambda\sum_{j=1}^n4^{-j}g_j,\qquad
 Y_n=\lfloor 3^n X_n\rfloor .
\end{equation}
Thus \(\lambda=1\) is included. For instance the two lists of bit pairs
\((11,10,00)\) and \((00,01,11)\) both give the ternary numerator \(-39\).
The vertical lists \((02,22)\) and \((00,00)\) both give numerator zero.

Let \(C_y\) count generation \(n\) vertices in cell \(y\). Define
\[
 T_n(t)=\sum_y\min(1,e^{-t}C_y),\qquad
 U_n(q)=\sum_{C_y>0} C_y^q .
\]
Slopes in these quantities will generally be implicit. For the slow
coordinate define
\begin{equation}\label{eq:press}
 p_m=\Law\left(\sum_{j=1}^m3^{m-j}f_j\right),\quad
 \phi_m(z)=\frac1m\log\sum_{p_m(y)>0}p_m(y)^z,\quad
 p(z)=\lim_m\phi_m(z).
\end{equation}
We use \(0\le z\le1\) and the total probability of each integer. Write
\begin{equation}\label{eq:iteration}
 \begin{aligned}
 I(t)&=a+\max_{0\le z\le1}\{zt-p(z)\},&
 Q_s&=\frac{rs-a}{1-r},\\
 t_0&=\frac{\tau}{1-r}-s,&
 t_{i+1}&=I(t_i)/r-s,\\
 L_h(s,\tau)&=w_h(t_h-Q_s)_+,&
 v_s(\tau)&=a-\lim_{h\to\infty}L_h(s,\tau).
 \end{aligned}
\end{equation}
Only the displayed loss uses a positive part. The iteration itself
keeps signed values. The limits in \eqref{eq:press} and
\eqref{eq:iteration} exist.

\begin{theorem}[Counts and dimensions]\label{th:main}
Fix the copy and offspring laws. Almost surely, simultaneously for all
\(\lambda\ne0\),
\begin{align}
 \lim_n n^{-1}\log T_n(n\tau)&=v_s(\tau) &&(0\le\tau\le s),\label{eq:clip}\\
 \lim_n n^{-1}\log U_n(q)&=\max_{0\le\tau\le s}\{q\tau+v_s(\tau)\}
      &&(0\le q\le1),\label{eq:raw}\\
 \Bdim K_\lambda&=\Pdim K_\lambda=v_s(0)/a .\label{eq:box}
\end{align}
The first two limits are uniform on compact sets of nonzero slopes and
on the displayed parameter intervals. For rows of \(\lfloor e^{ns}\rfloor\)
independent words of length \(n\) with law \(P^n\), the same conclusions
for counts and powers hold with \(v_s(\tau)=\min(a,s-\tau)\), under
any coupling of the rows.

For each fixed \(\lambda\ne0\), almost surely
\begin{equation}\label{eq:H}
 \Hdim K_\lambda=d_{\rm H}(s):=\min\left(1,\frac1a\min_{r\le z\le1}
                          \{zs+p(z)\}\right).
\end{equation}
Set \(h_1=-p'(1)\) and \(s_c=(a-p(r))/r\). The box dimension is one
exactly for \(s\ge s_c\), and \(d_{\rm H}(s)<v_s(0)/a\) exactly for
\(h_1<s<s_c\). Among integer offspring means greater than one only
three lies in this interval. Almost surely the upper bound
\(\Hdim K_\lambda\le d_{\rm H}(s)\) holds for every \(\lambda\ne0\)
simultaneously. Thus inside the interval the gap is strict even for
a slope chosen from the tree.
\end{theorem}

\pagebreak[3]
\begin{theorem}[Critical law]\label{th:crit}
The pressure is real analytic with \(p''>0\) on \(0<z\le1\), with
continuation through \(1\). As \(s\uparrow s_c\), put
\[
 D=\pi\sqrt{\frac{2r p''(r)}{s_c-s}} .
\]
For each copy law there is a positive continuous nonconstant
one-periodic function \(\cP\) such that
\begin{equation}\label{eq:period}
 1-v_s(0)/a=r^D\big(\cP(D)+o(1)\big).
\end{equation}
The least \(h\) with \(L_h(s,0)=a-v_s(0)\) is \(D+O(1)\).
The Hausdorff deficit in \eqref{eq:H} is exactly
\((s_c-s)/\log4\) for \(s<s_c\) sufficiently close to \(s_c\).
\end{theorem}

These are asymptotics of deterministic rates after taking the generation
limit. We make no joint probability claim as the offspring law varies.
The depths counted here are global constraints on word masses. They
may move with the generation, but cannot depend on the word or target.
At \(s=a\) the strict inequalities \(0<L_1(a,0)<L_2(a,0)\) hold for
both laws (Proposition~\ref{prop:second}). Thus even at \(\lambda=1\)
the best single interior constraint overestimates the box dimension.

The common event in \eqref{eq:box} uses a separate probability argument.
The Hausdorff lower bound uses a measure chosen for a specified slope.
By Fubini the latter result also holds for almost every slope on almost
every tree. Indeed the compact images are measurable as limits of
finite ones in Hausdorff distance, and the Hausdorff dimension tests
can use finite covers by rational open intervals. This implication
alone would not give equality in \eqref{eq:H} at an arbitrary slope
selected from the labelled tree.

\subsection{Context and organization}

Pemantle and Peres \cite[Theorem 1.1]{PP} compare polar targets of
trees of the same mean under the positive finite-variance offspring
hypotheses. Their comparison concerns the probability of hitting a
target over the labels. Here we count the cells hit in one labelling,
including effects of multiplicity. Allaart and Streck
\cite[Theorem 2.1]{AS} compute Hausdorff and box dimensions for independent
labels on a full tree of constant degree in self-similar geometry.
Their hypotheses (O1)--(O3) include a feasible bounded open set
\(U=\operatorname{int}(\overline U)\) with disjoint first-level open
images. With common contraction \(c\) and label law \(P_0\), their
formula maximizes \(\min\{H(Q),s-D(Q\Vert P_0)\}/|\log c|\) over
letter laws \(Q\), for log degree \(s\). Barral and Feng
\cite{BF,BFproj} study random sponges, factors and projected cascades.
Barral and Brunet \cite{BB} use inhomogeneous measures for percolation
on sponges. A comparison below with the random carpet formulas of
Gatzouras and Lalley gives the same threshold equation and a different
box value. For independent retention with common probability \(p_0\)
on an \(N\)-by-\(M\) grid, \(M>N\), Kuure, Myllyoja and Py\"or\"al\"a
\cite[Theorems 1.4 and 1.5]{KMP} obtain, conditional on survival,
simultaneous dimension preservation up to one in oblique directions
for \(p_0>1/(MN)\), and intervals there for \(p_0>1/M\).
In \eqref{eq:image} even siblings with identical labels can have
distinct futures, and the image of a subtree has a different effective
slope. We compute the projected rates with both this change of slope
and exact digit coincidences. Full dimension here makes no assertion
about intervals.

For deterministic carpets of irrational type, Ferguson, Jordan and
Shmerkin \cite[Theorem 1.1]{FJS} give a nonprincipal projection theorem
for Hausdorff dimension. Ferguson, Fraser and Sahlsten
\cite[Theorem 1.4]{FFS} treat Bernoulli measures for bases with
irrational log ratio. Py\"or\"al\"a \cite[Theorem 1.1]{Pyo} allows
overlaps for diagonal self-affine measures with an anisotropic map
and a pair of contraction moduli with irrational log ratio.
Falconer's capacities \cite[Theorem 1.1]{Fal} describe typical box and
packing projections. Ma \cite{Ma} has announced joint work with Feng
and Simon on exact projection profiles for homogeneous Gatzouras--Lalley
carpets. We make no priority claim for those typical values.
Section~\ref{sec:det} also treats a prescribed smooth map. Its proof
uses input laws that may vary with resolution and within a single word.

Banaji and Kolossv\'ary \cite{BK} already obtain a closely related
iteration for intermediate dimensions. We give the change of variables
in Section~\ref{sec:rec}. Critical passage through a neutral fixed point
has a developed theory, including the phase in parabolic transit
\cite[Section 2]{BSU}. Periodic critical amplitudes have been studied for
hierarchical models \cite{DIL,CG}. An inverse square root in a logarithmic
asymptotic also occurs for survival in a killed branching random walk
\cite[Theorem 1.2]{GHS}. Here the relevant observable is the loss upon reaching the
affine part of a convex function. That transition will exclude a constant
amplitude.

Section~\ref{sec:cap} introduces the constraints at ancestral depths.
Section~\ref{sec:geo} proves that a common input law realizes their
entropy bounds. Section~\ref{sec:rec} evaluates the resulting optimization,
and Section~\ref{sec:real} passes to actual trees. Sections~\ref{sec:mat}
and \ref{sec:tests} establish curvature, the threshold and a strict gain
from a second cut. Sections~\ref{sec:phase} and \ref{sec:haus} prove the
critical and Hausdorff formulas. Section~\ref{sec:det} compares prescribed
and typical images of deterministic carpets. Sections~\ref{sec:trees}
and \ref{sec:inv} give estimates on irregular trees and an inverse
result for controlled populations.

\section{Mass constraints at ancestral depths}\label{sec:cap}

For a finite law \(\nu\) write \(H(\nu)=-\sum\nu\log\nu\),
\(D(\nu\Vert P)=\sum\nu\log(\nu/P)\), using the usual zero conventions.
For \(0\le q<1\) write \(H_q(\nu)=(1-q)^{-1}\log\sum_{\nu>0}\nu^q\),
and set \(H_1=H\).
We work on positive input support. Labels coupled with at most \(J\)
possible partners in either direction have entropies differing by at
most \(\log J\), including at orders zero and one. This follows by
refining both by their pair and using concavity or conditional entropy.

In Sections~\ref{sec:cap}--\ref{sec:real} take \(t\ge0\), with
\(t=n\tau,\ 0\le\tau\le s\) in the rate statements.
Let \(U_k\) denote a word prefix of length \(k\), writing \(P(u)\)
for its product probability. Given depths including \(0,n\), maximize
the mass of a measure \(F\) on length \(n\) words under the constraints
\begin{equation}\label{eq:cap}
 F(U_k=u,Y_n=y)\le P(u)\exp\{sk-t\one_{\{k=n\}}\}.
\end{equation}
Denote the maximum by \(M_n(t)\) when all depths are imposed, by
\(M_{n,K}(t)\) when just the depths \(\lfloor un\rfloor\), \(u\in K\),
are imposed. Here \(K\subset[0,1]\) is finite and includes both endpoints.
For a fixed target these constraints are nested along a tree. One may sum
the compatible leaf capacities upwards, clipping at each imposed bound.
A clipping is attained by scaling all contributions below it.
Different targets use disjoint words. Removing constraints compares
deterministic maxima and specifies no new sampling process.

For a probability \(Q\) on the words define the score
\[
 J_k=sk-t\one_{\{k=n\}}+\log P(U_k)-\log Q(U_k,Y_n).
\]
Normalizing an optimal mass to \(Q\) gives \(J_k\ge\log M_n(t)\) on
its support. Conversely, if all required scores exceed \(b\) on a set
of \(Q\)-mass \(p_0\), restriction of \(e^bQ\) to that set gives feasible
mass \(e^bp_0\). The means are
\begin{equation}\label{eq:mean}
 \E_Q J_k=sk-t\one_{\{k=n\}}-D(Q_{U_k}\Vert P)+H_Q(Y_n\mid U_k).
\end{equation}
An upper bound follows by taking the worst mean under a common law.
To reverse it we will use the following concentration observation.

\begin{lemma}[Information of a translated grid]\label{lem:six}
Suppose \(Q\) is a product of independent blocks, each of at most \(m\)
letters. Uniformly in \(k,n,\lambda\) and the block laws,
\[
 \E_Q|J_k-\E_Q J_k|^6\le C_m(n+1)^3 .
\]
For each \(\epsilon>0\) and each slope the probability of any deviation
exceeding \(\epsilon n\) among all \(k\) is \(O_{m,\epsilon}(n^{-2})\),
with a constant independent of the slope.
\end{lemma}
\begin{proof}
Resample one block independently. The old and new labels
\((U_k,Y_n)\) have the same law \(\mu\). From either label there are
boundedly many possible partners, since fixing the old and new block
specifies the changed prefix and translates the sum by a fixed amount.
One translated cell meets at most two cells. If the degree bound is
\(J\) and the labels are \(L,L'\), then
\[
 \E\frac{\mu(L')}{\mu(L)}
 =\sum_{b}\mu(b)\sum_{a:\,\mu(a)>0}\Prob(L'=b\mid L=a)\le J
\]
since at most \(J\) summands in the inner sum are nonzero. Reversing
the roles gives the same bound for the reciprocal. The absolute
change of log mass has bounded sixth moment. The change in \(\log P(U_k)\)
is bounded as well.

Expose blocks successively. Each martingale difference of conditional
expectations of \(J_k\) is a conditional expectation of such a resampling
difference, so has sixth norm bounded by a constant \(C\).
For successive partial sums \(S_j\), expand the sixth power. The linear
term in the increment has mean zero, and H\"older bounds the remaining
increase by \(\sum_{l=2}^6\binom6l C^l\|S_{j-1}\|_6^{6-l}\).
Induction gives \(\E S_j^6\le C' j^3\), since the leading bound on
the increase is \(O((C')^{2/3}j^2)\) for \(C'\ge1\). Markov's inequality
and a union bound prove the assertion.
\end{proof}

\subsection{Block costs}

The shifted digits \(f+11\) are \(0,5,11,16\) with weights
\((1,v,v,1)/M\), where \(v=1,3\) for the two laws respectively
and \(M=2+2v\). Shifting translates the integer. A block of length \(m\)
ranges over an interval of length \(8(3^m-1)\). In concatenating two
integers the low one is fixed modulo \(3^m\) if its length is \(m\).
Thus at most eight pairs give a specified total. Every residue occurs
by choosing digits from the low end, since every trit is available
at every carry. Grouping at most eight probabilities shows
\[
 8^{z-1}e^{m\phi_m(z)+l\phi_l(z)}
 \le e^{(m+l)\phi_{m+l}(z)}\le e^{m\phi_m(z)+l\phi_l(z)} .
\]
Subadditivity and iteration on multiples prove \eqref{eq:press} and
\begin{equation}\label{eq:phi}
 p(0)=a,\qquad p(1)=0,\qquad
 0\le\phi_m(z)-p(z)\le(1-z)\epsilon_m,\qquad
 \epsilon_m=\log8/m.
\end{equation}
The pressure is convex and nonincreasing. All finite slopes are bounded
in absolute value by \(\log8\) since each positive atom is at least
\(8^{-m}\).

For a law \(R\) on the support of \(p_m\) put
\[
 H_m(R)=H(R)/m,\quad x=a-H_m(R),\quad d=D(R\Vert p_m)/m,
 \qquad A(z)=(1-z)a-p(z).
\]
Use \(A_m\) for the same expression with \(\phi_m\). Expansion of
divergence to the normalized power \(p_m^z\) gives
\begin{equation}\label{eq:support}
 \min_R\{(1-z)x+zd\}=A_m(z).
\end{equation}
In any minimization increasing in both costs one can use just these
power tilts for \(0\le z\le1\). Replace a law of entropy below \(H(p_m)\)
by \(p_m\). Between that entropy and the maximum, continuity supplies
a matching tilt, and \eqref{eq:support} minimizes divergence at this
entropy. At the maximum use the uniform law.

Write \(g_s=s-a\), \(b_s=rg_s/(1-r)\), and \(v(u)=\min(u/r,1)\).
For \(K\) as above split \((0,1]\) at the \(u,v(u)\) for \(u\in K\).
Assign one block law to each resulting interval and use \(x(t),d(t)\)
for its costs. Define
\begin{equation}\label{eq:cost}
 C(u)=-g_s u+\int_0^u d(t)\,\dd t+\int_u^{v(u)}x(t)\,\dd t
       +\tau\one_{\{u=1\}},\qquad
 B_m(K)=\min_{R(\cdot)}\max_{u\in K} C(u).
\end{equation}

\begin{proposition}\label{prop:cost}
For \(m\ge30\), the lower and upper limits of
\(a-n^{-1}\log M_{n,K}(n\tau)\) are between \(B_m(K)\) and
\(B_m(K)+\epsilon_m\), uniformly on compact sets of nonzero slopes.
The same bounds hold with all depths imposed if one uses
\[
 B_m^\infty=\inf_{(R_i)}\max\{0,C(1),\sup_{i\ge0} C(r^{i+1})\}
\]
with \(R_i\) on \((r^{i+1},r^i]\). In particular the limits exist.
\end{proposition}

\begin{proof}[Proof of the upper bounds on mass]
At \(k=\lfloor un\rfloor\) take \(b\) within a bounded distance of
\(nv(u)\). Conditional on the prefix the unknown fast sum has diameter
\(O_\lambda(4^{-k})=O_\lambda(3^{-b})\). If the slow block integers
between \(k\) and \(b\) are given too, at most \(O_\lambda(3^{n-b})\)
cells remain, allowing for bounded rounding. Partition each interval
in \eqref{eq:cost} into whole \(m\)-blocks and a remainder. For each
interval let \(R\) be the average of the marginal laws of its slow
integers under the normalized flow. Entropy subadditivity and concavity
give at most \(m H_m(R)\) per block on average. By the chain rule,
data processing and convexity, prefix divergence is at least the sum of
the corresponding \(md\)'s over complete blocks. Boundary letters
cost \(O_K(m)\) in the log estimate. Inserting in \eqref{eq:mean} yields
the lower bound \(B_m(K)-o(1)\) on the loss.

Take \(K_h=\{0,1,r,\ldots,r^h\}\), with \(K_0=\{0,1\}\). Write
\(x_i,d_i\) for the costs on shell \(i\). Then
\begin{align}
 C(1)&=\tau-g_s+\sum_{i\ge0}w_i d_i,\nonumber\\
 C(r^{i+1})&=w_i(x_i-b_s)+\sum_{j>i}w_jd_j .\label{eq:shell}
\end{align}
In the finite problem set \(R_j=p_m\) for \(j\ge h\), which minimizes
their contribution to every retained cost. All omitted costs are
at most \(w_h(a+|b_s|)\). Hence
\begin{equation}\label{eq:tail}
 B_m(K_h)\le B_m^\infty\le
 \max\{B_m(K_h),w_h(a+|b_s|)\}.
\end{equation}
The finite upper bounds therefore suffice for all depths.
\end{proof}

\section{Realizing the constraints at a prescribed slope}\label{sec:geo}

We first give a phase estimate also used for deterministic carpets.
The phase describes the relative positions of the two digit scales.

\begin{lemma}[Local projection estimate]\label{lem:local}
Let \(b\ge2\) be an integer and let a random environment \(Z\)
specify a finitely supported probability \(\sigma_Z\) on a fixed bounded
square. Suppose that for every \(\epsilon>0\) there are restrictions
of these probabilities, of mean removed mass \(o(1)\) as \(H\to\infty\),
such that every square of radius \(b^{-d}\), \(0\le d\le H\) integral,
has restricted mass at most
\[
 C_\epsilon\exp(\epsilon H-dc).
\]
For fixed \(B>1\), project by \(uX+v B^\theta Y\) at mesh \(b^{-H}\),
where \(u,v\) range in compact subsets of \(\R\setminus\{0\}\).
The Shannon entropy, averaged over \(Z\) and independent uniform
\(0\le\theta\le1\), is at least \(H\min(\log b,c)-o(H)\) uniformly
in the coefficients.
\end{lemma}
\begin{proof}
Discard environments with removed mass exceeding the square root of
its mean, and normalize the restrictions on the others. The square
bounds change by a factor at most two for large \(H\). Two points at
sup distance \(l>0\) land in the same cell for a proportion at most
\(C\min(1,b^{-H}/l)\) of phases. Indeed if \(l\) is larger than a fixed
multiple of the mesh, cancellation requires a vertical difference
of magnitude at least \(c_0 l\). The phase derivative of the projected
difference then has magnitude at least \(c_1 l\).
Group pairs at distances in \((b^{-d-1},b^{-d}]\), including the
innermost ball and the distances above one separately. The mean
collision probability is at most
\[
 C'_\epsilon (H+1)e^{\epsilon H-H\min(\log b,c)} .
\]
Shannon entropy dominates minus log collision probability. Jensen's
inequality permits taking the negative logarithm after phase averaging.
Entropy concavity restores the removed mass with a loss \(o(H)\) in
the lower estimate. Let \(\epsilon\downarrow0\).
\end{proof}

At fixed \(H\) the grid entropy for a finite law is Riemann integrable
in \(\theta\), since each atom has monotone or constant projected
position. The average along a rotation of irrational increment over
a long consecutive run tends to the integral uniformly in the starting
phase. This follows first for characters by a geometric sum and then by
continuous majorants and minorants. We will also use uniformity over
bounded coefficient ranges bounded away from zero. At fixed \(H\)
the number of changes of the grid labels is bounded uniformly there,
as is the entropy, so uniform discrepancy for intervals suffices.
Interval discrepancy tends to zero by first testing a fixed fine
partition.

\subsection{Entropy in the two digit streams}

Lift a tilt \(R\) to a law on complete \(m\)-letter blocks by the original
conditional law given the slow integer. Its divergence from the original
block law is \(md\). There are two useful uniform estimates.

First, \(H_m(R)\ge H_m(p_m)\ge\log(100/39)\). To check the latter, let
\(D_i\) be the four shifted digits and \(l_i\) their integer weights.
For \(V=(1000,630,667,394,282,195,120,32)\), extended by zero past
index 7, the vector with entries
\(\sum_{i,j}l_i l_j V_{|3c+D_i-D_j|}\), \(0\le c\le7\), is respectively
\[
 \begin{gathered}
 (5020,3304,3130,2324,1726,1194,731,195),\\
 (24500,15428,16350,9272,5334,2322,859,195).
 \end{gathered}
\]
Both are bounded by \(0.39 M^2 V\) entrywise. The running difference
of two independent integers cannot return to zero from absolute
value at least eight. Iteration starting at zero bounds
\(\sum p_m^2\) by \(0.39^m\), proving the assertion.

Second, complementing both bits at every position reflects the slow
integer about a constant midpoint and preserves its mass. Hence the
first bit is fair at every position under each lifted tilt. Conditional
on the bits and on \(V_2\), the first vertical digits remain independent.
When \(A_1=1\) the least possible entropy is
\(H(7/9,1/9,1/9)>0.66\). In fact at \(10\) the digit is uniform,
and at \(11\) the conditional copying probability is \(2\eta/(1+\eta)\),
unchanged on observing \(V_2\). Thus the mean conditional entropy of
\(V_1\) per letter exceeds \(0.33\). In particular for any choice of
the two tilts and \(m\ge30\),
\begin{equation}\label{eq:surplus}
 \log(100/39)-\epsilon_m+0.33r>a .
\end{equation}
The two tilts may differ because a fine window uses two disjoint
intervals of the word.

\begin{lemma}\label{lem:smooth}
Take \(m\ge30\). Use independent lifted blocks with a fixed finite
piecewise constant profile of tilts on the normalized index interval.
Round breakpoints to
block ends, using ordinary letters for any final remainder. For an
aligned \(k\) choose an aligned \(b\) within \(O(m)\) of
\(\min(k/r,n)\), \(k\le b\le n\). Let \(\cA\) give the whole prefix
through \(k\) and the bits through \(b\). Then
\[
 H_Q(Y_n\mid\cA)\ge (n-b)a-o(n).
\]
The error is uniform in \(k\) and on compact sets of nonzero slopes.
\end{lemma}
\begin{proof}
Write \(Y^{[j]}=\lfloor3^j X_n\rfloor\). Use steps of length \(H\),
a fixed large multiple of \(m\), at consecutive multiples \(j\) of
\(H\) after \(b\). Put
\[
 l=m\lfloor rj/m\rfloor,\qquad l'=m\lfloor r(j+H)/m\rfloor .
\]
Omit steps until \(k\le l\le l'\le j\), steps crossing a profile
boundary on either list and incomplete end steps. The total omitted
length after \(b\) is \(O_{m,\mathrm{profile}}(H+1)\).
In addition to \(\cA\), reveal bits through \(j\), both vertical lists
through \(l\), and second vertical digits through \(l'\). Call the
result \(\bb\). The tails give \(H(Y^{[j]}\mid\bb)=O_{m,\lambda}(1)\),
so
\[
 H(Y^{[j+H]}\mid Y^{[j]},\cA)
 \ge H(Y^{[j+H]}\mid\bb)-O_{m,\lambda}(1).
\]
After subtracting a known translation and multiplying by \(3^j\),
the fine grid experiment up to \(O_{m,\lambda}(1)\) entropy is
\begin{equation}\label{eq:window}
 S+5\lambda\,4^{m\theta}T,\qquad
 S=\sum_{i=1}^H3^{-i} f_{j+i},\quad
 T=\sum_{i=1}^{m\lfloor rH/m\rfloor}4^{-i} V_{1,l+i},\quad
 \theta=\{rj/m\}.
\end{equation}
Here \(V_{1,l+i}\) denotes the first vertical digit at \(l+i\).
We may use the shorter of the two possible fast lengths since
\(4^{m\theta-m\lfloor rH/m\rfloor}\le 4^{2m}3^{-H}\).
Thus the scaled error is \(O_{m,\lambda}(3^{-H})\), which permits
bounded grid overlap in both directions after any revealed translation.
The conditional distribution
is a product. The new slow blocks are untouched, and the fast blocks
use a known environment of bits and second vertical digits. Its
unconditional distribution on a run is a product of identical block
laws. This computation averages conditional entropies over the reveal.

Apply Lemma~\ref{lem:local} with \(b=3\) there. To see its square
bound, for each \(d\le H\) use the first \(m\lfloor d/m\rfloor\)
slow letters as a string of block integers and the first
\(m\lfloor rd/m\rfloor\) fast letters as a digit string. Retain samples
whose joint prefix probability given the environment is at most
\[
 C_m\exp\{\epsilon H-d(\log(100/39)+0.33r)\}
\]
for all \(d\). The mean mass removed tends to zero. Indeed each sum of
negative log probabilities consists of independent bounded block
variables under the joint draw, with means bounded below as just proved.
The \(L^2\) maximal inequality applied to the centered sums on each
list gives exceptional probability \(O_m(1/(\epsilon^2 H))\).
A square at this scale allows boundedly many cumulative integers
in each coordinate, by the tail diameters. Each slow integer has at
most \(8^{d/m}\) strings by the predecessor bound. The fast radix
representation of a finite digit string is injective. This proves
the required estimate with \(c=\log(100/39)+0.33r-\epsilon_m>a\).

The phase-averaged window entropy is therefore at least \(Ha-o(H)\).
At fixed \(H\), the increment \(rH/m\) is irrational since no
positive powers of 3 and 4 coincide. The averaging
observation following Lemma~\ref{lem:local} applies to each of the
finitely many runs with fixed laws. Short runs contribute \(o(n)\)
in total if their lengths are \(o(n)\), or one may use the uniform
discrepancy bound above a fixed run length. The chain rule on nested
grids, first \(n\to\infty\) and then \(H\to\infty\), proves the lemma.
The physical slope was held fixed during phase averaging.
\end{proof}

\begin{proof}[Completion of Proposition~\ref{prop:cost}]
Given \(U_k,Y_n\), the cumulative slow integer from \(k+1\) through
\(b\) has only \(O_{m,\lambda}(1)\) possibilities. The unknown fast
sum has diameter \(O_\lambda(4^{-k})\), and the remaining slow tail
has diameter \(O(3^{-b})\). If \(B\) denotes the string of intervening
block integers, then
\[
 H(B\mid U_k,Y_n)\le (b-k)\epsilon_m+O_{m,\lambda}(1).
\]
Thus, using that \(B\) is determined by \(\cA\),
\[
 H(Y_n\mid U_k)\ge H(B\mid U_k)+H(Y_n\mid\cA)
                         -H(B\mid U_k,Y_n).
\]
This chain rule keeps the ambiguity of the bridges between the prefix
and the meeting depth. Independence gives the first entropy as the
sum of the block entropies, and the divergence in \eqref{eq:mean} is
additive. Consequently for \(u=k/n\),
\begin{equation}\label{eq:joint}
 n^{-1}\E_Q J_k\ge a-C(u)-(v(u)-u)\epsilon_m-o(1).
\end{equation}
At the leaf use only the likelihood. Shifting to an adjacent aligned
prefix changes the unpenalized mean by \(O_m(1)\), by bounded
one-letter entropy and log likelihood. Treat the leaf penalty separately.

For a finite list use its optimizing tilts. For all cuts take the
profile for \(K_h\) continued by ordinary laws. The unpenalized cost
is affine between consecutive geometric depths, because \(u\) and
\(u/r\) change shells together until the latter reaches one. At the
leaf the penalty only increases the cost. Use \eqref{eq:tail} and
then let \(h\to\infty\). In either case Lemma~\ref{lem:six} and
restriction give the lower mass estimate, since one event works for
all the required scores. Finally let \(m\to\infty\) to squeeze the
upper and lower limits together. All estimates used for this squeeze
are uniform on the indicated compact sets. Scaling a feasible measure
shows that \(n^{-1}\log M_n(n\tau)\) is 1-Lipschitz in \(\tau\), giving
uniformity there too.
\end{proof}

In particular \(\max_Q\min_{0\le k\le n}\E_Q J_k\), divided by \(n\)
at \(t=n\tau\), has the same limit as \(n^{-1}\log M_n(n\tau)\).
Indeed the maximum dominates the log mass by normalization of a
flow, and the upper argument of Proposition~\ref{prop:cost} used only
the means for an arbitrary law. Equality here concerns the optimized
rates. The concentration lemma used a special family of trial laws.

\section{Optimal placement and evaluation of the cuts}\label{sec:rec}

\begin{theorem}\label{th:cuts}
For a finite \(K\) as in \eqref{eq:cost} write
\(L(K)=a-\lim_n n^{-1}\log M_{n,K}(n\tau)\).
Then \(L(K_h)=L_h(s,\tau)\) in \eqref{eq:iteration}, and
\[
 L(K)\le L_h(s,\tau)\quad\text{if }|K|\le h+2,\qquad
 \lim_n n^{-1}\log M_n(n\tau)=v_s(\tau).
\]
The first bound holds as a limsup of losses also for moving lists of
at most \(h\) interior depths, common to all words and targets.
\end{theorem}
\begin{proof}
Mix the costs of \(K\) by a probability \(\mu\) on \(K\), and write
\(D_\mu(t)=\mu([t,1])\). Minimizing the maximum equals maximizing
the minimum mixed cost. Indeed the attainable cost vectors plus the
positive orthant form a closed convex set by convexity and compactness.
Separate it from the open set of vectors strictly below the optimum in
every coordinate. The normal is nonnegative and can be normalized to
a probability. The coefficients of \(d(t),x(t)\) are \(D_\mu(t)\)
and \(D_\mu(rt)-D_\mu(t)\) almost everywhere. Using
\eqref{eq:support}, \eqref{eq:phi} and Proposition~\ref{prop:cost},
\begin{equation}\label{eq:mix}
 L(K)=\max_\mu\left\{\tau\mu(\{1\})+
 \int_0^1\left[D_\mu(rt) A\left(\frac{D_\mu(t)}{D_\mu(rt)}\right)
                  -g_s D_\mu(t)\right]\dd t\right\}.
\end{equation}
Use zero for a perspective term with zero denominator.

Write \(t=r^i u\), \(r<u<1\), and \(y_i=D_\mu(r^i u)\). For almost
every \(u\) this is a nondecreasing sequence in \([0,1]\) with at most
\(h\) increases. Bound the leaf bonus by \(\tau y_0\). The resulting
upper bound in \eqref{eq:mix} is the average with respect to
\(\dd u/(1-r)\) of
\begin{equation}\label{eq:compress}
 (\tau-g_s)y_0+\sum_{i\ge0}w_i
 \left[y_{i+1}A(y_i/y_{i+1})-b_s(y_{i+1}-y_i)\right].
\end{equation}
Indeed \(\sum w_i y_i=y_0+\sum r^{i+1}(y_{i+1}-y_i)\).
Plateaus have zero summand. At a gap before a later increase,
delete the remaining increases if their total contribution is
nonpositive. Otherwise shift the tail back across the gap, multiplying
its contribution by an inverse power of \(r\). After finitely many
steps all increases are consecutive from the start. Such a sequence
is realized for every \(u\in(r,1)\) by placing \(y_0\) at 1, the
increments at \(r^{i+1}\), and the balance at zero. Each original
integrand is thus bounded by the same maximum for \(K_h\).

For moving lists pass to convergent subsequences of depth fractions.
Let \(P_{\min}\) be the smallest positive letter probability.
Given a cap at \(k\), multiplying the flow by \(P_{\min}^l\)
suffices for the cap at \(k+l<n\) by inclusion of atoms. Conversely,
summing the caps there and scaling by \(e^{-sl}\) suffices at \(k\).
These directions also work from the root to an interior cut and
from the penalized leaf back to an interior cut, respectively.
Starting with the limiting list, rounded to integer depths, a common
factor \(e^{-o(n)}\) therefore enforces the moving list, including
points that coalesce or approach the endpoints.

To evaluate \(K_h\), temporarily omit the root and let \(E_i\) be
the optimized signed maximum with \(i\) interior cuts at finite
block size. The unused earlier part of the word has ordinary law.
Adding shell \(i\) charges every old test the same divergence \(w_i d\)
and adds one test. By the two-cost case of separation,
\[
 E_0=\tau-g_s,\qquad
 E_{i+1}=\min_R\max\{E_i+w_i d,w_i(x-b_s)\}
 =\max_{0\le z\le1}\{zE_i+w_i[A_m(z)-(1-z)b_s]\}.
\]
For fixed \(h\) replace \(A_m\) by \(A\) in the limit. Substitution
of \(E_i=w_i(t_i-Q_s)\) gives \eqref{eq:iteration}. Restore the root
by taking the positive part. Equation~\eqref{eq:tail} now proves the
all-depth claim.
\end{proof}

Two useful error statements follow. In \eqref{eq:mix} for \(K_h\)
one has \(D_\mu(r t)=y_{i+1}\) and \(D_\mu(t)=y_i\) on shell \(i\).
Replacing \(A\) by \(A_m\) loses at most
\(\epsilon_m\sum_i w_i(y_{i+1}-y_i)\le w_0\epsilon_m\).
Thus \(0\le a-v_s(\tau)-B_m^\infty\le w_0\epsilon_m\). This is
an additive block error, with no relative accuracy guaranteed near
saturation. Also, using the unsummed form of \eqref{eq:mix},
\begin{equation}\label{eq:ordered}
 a-v_s(\tau)=\max_{0\le y_0\le y_1\le\cdots\le1}
 \left\{\tau y_0+\sum_{i\ge0}w_i
 [y_{i+1}\{a-p(y_i/y_{i+1})\}-s y_i]\right\}.
\end{equation}
Eventually constant sequences suffice for the supremum by uniform tails.

\subsection{Relation to an intermediate dimension calculation}

For an ordinary table of \(C\) occupied columns with multiplicities \(N_i\)
and total \(N\), temporarily use \(a=\log C\),
\(p(z)=\log\sum_i(N_i/N)^z\). Let the grid bases be \(m_0,M_0\)
with log ratio \(r\). For nonconstant multiplicities and \(h\ge1\),
in \cite[Theorem 2.1 and (2.2)--(2.5)]{BK} take
\[
 \theta=r^h,\qquad
 \sigma=\frac{\log C}{\log m_0}+\frac{\log N-s}{\log M_0}.
\]
At argument \(\log N+t\) their rate function is \(I(t)\) when
\(p'(0)\le t\le p'(1)\), since the maximizing parameter then belongs
to \([0,1]\). Subtracting \(\log N\) from their iterates gives
\(t_0=-s\) and the update in \eqref{eq:iteration}. At index \(h+1\)
their equation becomes
\[
 r^{-1}\log N-(r^{-1}-1)(\log N+t_h)-\sigma\log M_0
       =(r^{-1}-1)(Q_s-t_h)=0 .
\]
This is the zero-loss boundary. The boundary lies between \(a\) and \((a-p(r))/r\)
by the strict tangent inequalities proved in Section~\ref{sec:tests}.
There all iterates up to the boundary are in the stated slope interval,
since the initial value is above \(p'(0)\) and the final one below
\(p'(1)\). Integer tables \(N_i=M^m p_m(i)\) on the occupied integers
fit for instance in bases \(3^{2m},4^{2m}\). Their normalized log column
count tends to \(a=\log3\), and \eqref{eq:phi} gives convergence of
each fixed number of iterations. This correspondence explains part
of the optimization. The positive loss and its realization by the
random scalar image require additional arguments.

\section{From word masses to a labelled tree}\label{sec:real}

\subsection{The upper bound with a slope chosen from the sample}

Fix a compact slope range \(J\subset\R\setminus\{0\}\).
For one realization choose a slope maximizing \(T_n(n\tau)\) on \(J\).
There is a maximizer because the finite labels take only finitely
many values, and a measurable choice is possible since the finite
labelled trees form a countable set. Divide each cell's clipped count
equally among its particles, then take expectations of the resulting
word weights. The resulting mass \(F\) has total \(\E\sup_J T_n(n\tau)\).
For a prescribed slope this construction satisfies \eqref{eq:cap} by
counting expected prefix occurrences. For a selected slope we use a
weaker constraint.

At each \(k\) and meeting depth \(b\) used in the upper proof of
Proposition~\ref{prop:cost}, let \(B\) give the intervening slow block
integers, including the boundary remainders. For fixed \(U_k=u,B=B_0\)
all continuations use at most \(C_J3^{n-b}\) cells at the chosen slope,
uniformly in its choice. Hence
\[
 F(u,B_0)\le C_J3^{n-b}e^{sk}P(u),\qquad
 F(w)\le e^{sn-n\tau}P(w).
\]
Indeed the whole group has mass at most one per cell and vanishes
unless \(u\) occurs. Its occurrence probability is bounded by the
expected number \(e^{sk}P(u)\). Both \(U_k\) and \(B\) are functions
of the word alone. Writing \(Q=F/\|F\|_1\), the first constraint gives
\[
 \log\|F\|_1\le sk-D(Q_{U_k}\Vert P)
          +H_Q(B\mid U_k)+(n-b)a+O_J(1).
\]
The leaf gives \(ns-n\tau-D(Q\Vert P^n)\) as a separate upper
bound. These are precisely the bounds needed for the finite lists
\(K_h\) in Proposition~\ref{prop:cost}. In particular we have never
conditioned on the selected slope. Letting \(h\to\infty\) gives
\[
 \limsup_n n^{-1}\log\E\sup_J T_n(n\tau)\le v_s(\tau).
\]
Markov's inequality at an exponential slack and Borel--Cantelli give
the required almost sure upper bound. This argument avoids a union
bound over exponentially many slopes for a first-moment estimate.

\subsection{Lower bound and amplification}

Fix a slope and allow also an experiment of length \(l\) below a fixed
initial prefix. Keep the original grid, coefficients and penalty \(t\)
and restart the population clock. Write \(M\) for its all-depth optimum
and \(F\) for an optimizer. Then \(M\ge e^{-t}\) by using \(e^{-t}P\).
At any intermediate depth \(k<l\), let \(m_u\) be the corresponding
restarted optimum below \(u\). Suffix sums at two prefixes of the
same depth differ by translation. Their grids cover one another with
multiplicity at most two even after specifying any further prefix.
Dividing the entire suffix flow by two therefore transfers it once,
and the \(m_u\)'s are within a factor two. Mixing restarted flows with
weights \(P(u)\) fits the earlier constraints since each restarted
root allows at most one per target. Restriction gives the other bound,
so
\begin{equation}\label{eq:restart}
 \sum P(u)m_u\le M\le \rho^k\sum P(u)m_u,\qquad
 F(u)\le 2\rho^k P(u)M,\qquad m_u\ge M/(2\rho^k).
\end{equation}
The middle bound follows by restricting \(F\) to \(u\) and using
\(m_u\le2M\). The coefficient in suffix units need not equal the
original slope.

Give a particle with word \(w\) weight \(F(w)/(\rho^lP(w))\le e^{-t}\).
Let \(N\) be the sum of weights, \(D_y\) their totals by cell, and
\(V=\sum D_y^2\). With \(c=\E[\xi(\xi-1)]/\rho^2\),
\begin{equation}\label{eq:mom}
 \E N=M,\qquad \E N^2\le(1+2cl)M^2,\qquad \E V\le(1+cl)M .
\end{equation}
Indeed diagonal terms cost at most \(e^{-t}M\). Ordered pairs last
together at level \(k<l\) number
\(\rho^k\E[\xi(\xi-1)]\rho^{2(l-k-1)}=c\rho^{2l-k}\)
in expectation.
Given the first path's letters, the expected partner weight is
\(F(u)/(\rho^lP(u))\), or \(F(u,y)/(\rho^l P(u))\) if a collision
is required. Apply \eqref{eq:restart} and \eqref{eq:cap}.
Paley--Zygmund at \(M/2\) and Markov for \(V\) show that with
probability at least \(c_1/(l+1)\) one has \(N\ge M/2\) and
\(V\le c_2(l+1)^2M\). On this event Cauchy--Schwarz gives
\[
 T_l(t)\ \ge\ \sum_y \frac{D_y}{1+D_y}
       \ \ge\ \frac{N^2}{N+V}\ \ge\ c_3 M/(l+1)^2
\]
with the retained final grid.

The population martingale \(Z_k/\rho^k\) converges almost surely and
in \(L^2\) to a positive limit. Its increments have summable second
norms \(\sqrt{\Var\xi}\,\rho^{-1-k/2}\). The limit has mean one, and
its probability \(p_0\) of vanishing satisfies \(p_0=\E p_0^\xi\),
hence is zero. At \(k=\lceil 8\log n/s\rceil\), eventually \(Z_k\ge n^4\).
Conditionally on the past on this size event, failure in every
descendant tree costs at most \(\exp(-c_4 n^3)\). By
\eqref{eq:restart}, one success gives
\[
 T_n(t)\ge \frac{c_3 M_n(t)}{2\rho^k(n-k+1)^2}\ge n^{-C}M_n(t)
\]
for a fixed \(C\) and large \(n\). This comparison uses the original
length-\(n\) capacity, so no uniform entropy estimate as the effective
descendant slope tends to zero is required.

Use a \(3^{-n}\)-net in \(J\) of size \(O_J(3^n)\), and integer
penalties in \([0,ns]\) together with \(ns\). Even after these tests
the failure probabilities intersected with the size event are summable.
Moving to a neighboring slope changes every sum by \(O(3^{-n})\).
Each grid label therefore has boundedly many partners, which compares
the two clipped counts within a constant factor by subadditivity of
clipping. Proposition~\ref{prop:cost} is uniform on the net. The log
clipped counts are 1-Lipschitz in \(t\). The upper bound on a countable
dense set of \(\tau\)'s and the lower bound just proved yield uniform
convergence in \eqref{eq:clip}. Exhaust the slopes by countably many
compact ranges.

For independent sampling, just the root and leaf give the optimum
\(\sum_y\min(1,e^{ns-t}P(Y_n=y))\), by proportional allocation.
Its exponent is \(\min(a,s-\tau)\) by Proposition~\ref{prop:cost}
for \(K_0\). The upper bound for the sample follows by diameter and
population. For the lower bound split the row into \(n^4\) independent
groups of size \(L=\lfloor\lfloor e^{ns}\rfloor/n^4\rfloor\), discarding
the remainder. With \(L\) in place of \(e^{ns}\) the two-cut optimum
\(M'\) loses at most a polynomial factor. Weight a word by its
optimizing mass divided by \(LP(w)\). Independence gives
\(\E N=M'\), \(\E N^2\le (M')^2+e^{-t}M'\le2(M')^2\) and
\(\E V\le2M'\), since \(M'\ge e^{-t}\). Each group thus has a
constant success probability for a constant fraction of \(M'\).
The same nets work. No independence between rows is needed.

\subsection{Powers and infinite rays}

For \(0\le q\le1\), \(U_n(q)\ge e^{qt}T_n(t)\). Conversely round
\(\log C_y\) down on the integer penalty grid for counts \(C_y\le e^{ns}\)
and sum over bins, losing at most a factor \(e\) per bin. Larger counts
contribute together at most \(Z_ne^{-(1-q)ns}=O_\omega(e^{qns})\),
and \(v_s(s)=0\), since \(P^n\) attains the total leaf cap of one at
\(t=ns\). This proves \eqref{eq:raw} uniformly.
For empirical probabilities divide the counts by \(Z_n\).
For \(q<1\) subtract \(qs\) from \eqref{eq:raw} and divide by \(1-q\)
to obtain the limiting R\'enyi entropy per generation. The endpoint
\(q=1\) of the raw formula only counts particles. Uniformity after
division by \(1-q\) is not asserted.

All finite paths extend and the tails in \eqref{eq:image} are
\(O_\lambda(3^{-n})\). The number of occupied cells for \(K_\lambda\)
therefore agrees up to bounded factors with \(T_n(0)\). Interpolation
between successive meshes gives the box limit. The common event may
be imposed on all descendant trees, by a countable intersection over
possible vertices. Each nonempty relatively open piece of \(K_\lambda\)
contains the image of a sufficiently deep subtree, a translate and
rescaling of the corresponding set at slope \(\lambda(3/4)^k\).
It thus has the full box dimension. In any countable cover the relative
closures of the pieces include one with nonempty interior by Baire's
theorem. Closure preserves upper box dimension, so the countable-cover
characterization of packing dimension gives \eqref{eq:box}.

\section{Curvature after merging the integers}\label{sec:mat}

We give the spectral argument to account for the last carry and for
strict positivity of the variance. Related spectral gap and perturbation
results for products of nonnegative matrices appear in
\cite[Sections 4, 6 and 7]{BM}. The nonzero rows and columns and
the positive product below verify their condition (C) for the finite
matrix support. We retain a separate observable for the terminal
carry when taking derivatives.

Read the shifted digits from the least significant end. For \(i=0,1,2\)
use the eight-state matrices
\[
 T_i(c,k)=M^{-1}\sum_{j:\ c+D_j=3k+i}l_j,\qquad 0\le c,k\le7 .
\]
Their rows are nonzero, as are their columns since the four intervals
\(D_j+[0,7]\) cover \([0,23]\). For a trit word \(w\) let \(T_w\) be
the product in reading order. The word \(B=2011202210\) gives a
strictly positive matrix. Multiplying the ten integer matrices \(MT_i\)
in this order gives minimum entry 1 and 9 respectively.

\begin{proposition}\label{prop:analytic}
The analyticity and curvature assertions of Theorem~\ref{th:crit}
hold. For the law \(R_{m,z}\) proportional to \(p_m^z\), \(0<z\le1\),
\[
 \Var_{R_{m,z}}\big(-\log p_m(Y)\big)=m p''(z)+O_z(1).
\]
\end{proposition}
\begin{proof}
For probability rows on the closed simplex set
\[
 u_w(x)=xT_w\one,\quad F_wx=xT_w/u_w(x),\qquad
 \cT_z f(x)=\sum_i u_i(x)^z f(F_i x),\quad V_z(x)=\sum_k x_k^z .
\]
For real \(0<z\le1\), write \(A_n(x)=\cT_z^n\one(x)=\sum_{|w|=n}u_w(x)^z\).
A deterministic incoming carry permutes residues. The terminal carry
splits each residue into at most eight atoms. Mixing initial carries
costs another bounded factor by concavity and subadditivity of the power.
Thus uniformly in \(n,x\), by \eqref{eq:phi},
\begin{equation}\label{eq:trans}
 A_n(x)\asymp e^{np(z)},\qquad
 \sum_{|w|=n}\|T_w\|^z\le\sum_{k=0}^7 A_n(e_k),\qquad
 \sum_y p_n(y)^z=(\cT_z^n V_z)(e_0).
\end{equation}
Here \(e_k\) is the unit row and the norm is maximum row sum.
The last identity follows by keeping both emitted word and terminal
carry, whose joint probabilities are the entries of \(e_0 T_w\).

\paragraph{Contraction.}
Fix \(0<\alpha<z\) and use ordinary \(\ell^1\) distance on the simplex.
On complex \(C^\alpha\) put \(Q=e^{-p(z)}\cT_z\). We claim
\begin{equation}\label{eq:gap}
 \|Q^n f\|_\infty\le C\|f\|_\infty,\qquad
 [Q^n f]_\alpha\le C\|f\|_\infty+C\theta^n[f]_\alpha,\quad \theta<1 .
\end{equation}
Under the probability weights \(u_w(x)^z/A_n(x)\), at any aligned
block of ten places with \(j\ge10\) places left, the conditional
probability of \(B\) is
\(u_B(y)^z A_{j-10}(F_By)/A_j(y)\) for the current row \(y\).
It is uniformly positive by \eqref{eq:trans}. If \(k(w)\) counts
aligned hits, iterated conditioning and summation over unit rows give
for each \(0\le d<1\)
\[
 e^{-np(z)}\sum_{|w|=n}\|T_w\|^z d^{k(w)}
       \le C_d\theta_d^n,\qquad \theta_d<1 ,
\]
where \(0^0=1\).

For positive rows the spread
\((\max_i x_i/y_i)/(\min_i x_i/y_i)-1\) dominates their distance
after normalization. It cannot increase under any \(T_i\), since
new ratios before normalization are averages of the old. For \(T_B\)
with entries in \([m_B,M_B]\), each averaging law dominates
\((m_B/M_B)y\) for normalized \(y\). Removing the common part shows
that the spread contracts by at least the factor \(1-m_B/M_B<1\).
The first hit sends even boundary rows to positive rows with spread
at most \(C\|x-y\|_1\), by the entry bounds.

In the difference of the two operator values the change in weights
costs \(C\|f\|_\infty\) in seminorm by
\(|u_w(x)^z-u_w(y)^z|\le\|T_w\|^z\|x-y\|_1^z\).
For the change in function values use
\[
 \|F_vx-F_vy\|_1\le 2\|T_v\|\|x-y\|_1/u_v(x).
\]
With no hit take \(v=w\) and absorb the denominator into \(u_w(x)^z\).
For first hit \(w=vBc\), apply the last inequality to \(v\) and the
spread estimate thereafter. Since
\(u_w(x)\le u_v(x)\|T_B\|\|T_c\|\), the coefficient before normalization
of \([f]_\alpha\|x-y\|_1^\alpha\) is bounded by
\(C\|T_v\|^z\|T_c\|^z d^{k(c)}\) for some \(d<1\).
Use the hit bound with \(d=0\) on \(v\) and with this \(d\) on \(c\).
Summing over split positions preserves exponential decay. This proves
\eqref{eq:gap}.

\paragraph{Simple leading eigenvalue.}
A Lipschitz partition of unity on a fine finite ball cover and evaluation
at the centers give a bounded finite-rank operator \(J\) on \(C^\alpha\)
with \(\|1_{\rm op}-J\|_{C^\alpha\to C^0}\) as small as desired.
Fix it, then choose \(n\) large in \eqref{eq:gap}. Thus \(Q^n\) is
finite rank plus an operator of norm less than one. Outside that
smaller disk its resolvent reduces to inversion of a finite matrix
with analytic determinant nonzero at infinity. By spectral mapping
the spectrum of \(Q\) near the unit circle consists of isolated
eigenvalues of finite multiplicity. Its powers are bounded.

The Ces\`aro averages of \(Q^j\one\) are uniformly H\"older and
bounded above and away from zero. A uniformly convergent subsequence
gives a positive H\"older fixed function \(H_z\). Conjugate by \(H_z\)
to get a Markov operator with positive probabilities for every trit.
For a unit-modulus eigenvalue \(\lambda_0\), at a point \(x\) of
maximum eigenfunction modulus, equality in the triangle inequality
forces the values at \(F_wx\) to be \(\lambda_0^{|w|} f(x)\).
The words \(B^j\) and \(i B^j\) approach the same limiting direction
by the spread contraction, which also makes the successive distances
summable. Thus \(\lambda_0=1\). Real harmonic functions have equal
extrema by the same limit, and power boundedness excludes nontrivial
Jordan blocks. This proves simplicity and the gap.

\paragraph{Differentiation.}
Since \(u_i\) are bounded away from zero and \(F_i\) are Lipschitz,
\(\cT_\zeta\) is analytic in operator norm near \(z\).
The resolvent integral around the simple eigenvalue gives an analytic
rank-one projection by the Neumann series. On the complementary
space the resolvent on a smaller circle in modulus gives exponentially
smaller power bounds, locally uniformly. The leading eigenfunction
can be normalized at one row and stays positive on the nearby real
axis. By \eqref{eq:trans} the logarithm of the leading eigenvalue
is \(p\), giving continuation also at 1. The vector \(V_\zeta\) is
analytic in \(C^\alpha\) for \(\Re\zeta>\alpha\), taking \(0^\zeta=0\).
Indeed integration of \(|\zeta|t^{\Re\zeta-1}\) bounds the H\"older
norm locally uniformly, and Cauchy estimates on values and differences
give norm convergence of the Taylor series. Consequently near \(z\)
\[
 \sum_{p_n(y)>0}p_n(y)^\zeta=e^{np(\zeta)}
                 (c(\zeta)+O(\theta_1^n)),\qquad
 \theta_1<1,\quad c(z)>0 ,
\]
where positivity follows from \eqref{eq:phi}. Taking logs on a smaller
disk and differentiating twice proves the variance assertion. The first
derivative at 1 gives \(H(p_n)/n\to h_1\).

Finally put \(U=\partial_z\log H_z\) and
\(\pi_i(x)=e^{-p(z)}u_i(x)^z H_z(F_ix)/H_z(x)\). There is an invariant
probability \(\nu\) for these transitions by averaging on the compact
simplex. Differentiate \(\sum_i\pi_i=1\) twice and integrate at the
given \(z\). Stationarity cancels the differences of second log
derivatives of \(H_z\), giving
\[
 p''(z)=\int\sum_i\pi_i(x)
 [\log u_i(x)+U(F_i x)-U(x)-p'(z)]^2\,\dd\nu(x).
\]
If zero, every bracket vanishes on the support. The support is invariant
under every \(F_i\) and contains a strictly positive row \(x\) by
applying \(F_B\). Telescoping gives \(u_w(x)\asymp e^{np'(z)}\)
uniformly in words of length \(n\). Their sum is one, so
\(p'(z)=-\log3\). Constant words force \(\|T_i^n\|\asymp3^{-n}\)
since \(x\) is positive. The Perron eigenvalue of the integer matrix
\(MT_i\) would be \(M/3\), a rational noninteger root of a monic
integral polynomial. This is impossible for both \(M=4\) and \(M=8\).
\end{proof}

\section{Threshold and strict improvement at three children}\label{sec:tests}

Set \(\tau=0\), \(t_*=p'(r)\), \(t_+=p'(1)\),
\(Q_c=Q_{s_c}\), \(G(t)=I(t)/r-s_c\).
Strict convexity and \(p(0)=a,\ p(1)=0\) give
\begin{equation}\label{eq:planes}
 -s_c<t_*<Q_c=-p(r)/(1-r)<t_+,\qquad
 h_1<a<s_c .
\end{equation}
The first inequality compares the secant from zero with the tangent,
and the next two use the secant to one. Also
\(h_1\ge\log(100/39)>\log2\) by the collision estimate, and
\(s_c<\log4\) since \(p(r)>0\), for example by \eqref{eq:phi}
and the entropy bound. The choices \(z=r,1\) in \(I\) give
\begin{equation}\label{eq:aff}
 I(t)/r-s\ge t+s_c-s,\qquad
 I(t)/r-s\ge Q_s+(t-Q_s)/r .
\end{equation}
Equality in the first holds just at \(t_*\), and in the second just
at \(t\ge t_+\).

At \(s_c\) the orbit from \(-s_c\) increases to \(t_*\) from below,
by monotonicity, strict increase near \(t_*\), and \eqref{eq:aff}.
Increasing \(s\) decreases each iterate and increases \(Q_s\).
This gives saturation at and above \(s_c\). Below it the orbit escapes.
Write
\[
 N=\min\{h:t_h>Q_s\},\qquad M_s=\min\{h:t_h\ge t_+\}.
\]
Since \(Q_s<t_+\), \(N\) first detects a positive loss, while \(M_s\)
first gives its exact value. Indeed the signed losses increase strictly
up to \(M_s\) by the second inequality in \eqref{eq:aff}, and are
constant afterwards. Thus \(M_s\) is the least possible number of
interior depths by Theorem~\ref{th:cuts}. For \(s\le h_1\) it is zero.
Near \(s_c\) from below, monotonicity and strict increase just below
\(t_+\) give
\begin{equation}\label{eq:exit}
 a-v_s(0)=w_{M_s}(t_{M_s}-Q_s),\qquad
 t_+-Q_s\le t_{M_s}-Q_s<(t_+-Q_s)/r .
\end{equation}
Also \(M_s-N=O(1)\) there, since \(G(t)-t\) is bounded away from
zero between \(Q_s\) and \(t_+\) for \(s\) close to \(s_c\).
The exit factor at detection alone could be arbitrarily small.

\subsection{An arithmetic test for a second constraint}

\begin{proposition}\label{prop:second}
For both laws \(0<L_1(a,0)<L_2(a,0)\).
\end{proposition}
\begin{proof}
Put \(c=\max_{[0,1]}A(z)>0\), \(\delta_*=a-h_1\) and
\(\Psi(t)=\max_{[0,1]}(zt+A(z))\). By the signed recurrence,
\[
 L_1=w_0c,\qquad L_2-L_1=w_1\{\Psi(c/r)-c/r\}.
\]
The latter is positive precisely for \(c<r\delta_*\), by the derivative
at 1. We supply finite integer bounds for this strict comparison.
Let \(U\) bound the limsup per trit of the divergence from uniform
residues to the ordinary shifted residue law modulo \(3^m\).
Lift uniform residues by the ordinary conditional law of the terminal
carry. Then \(x\le0\) and the divergence cost is unchanged. The
ordinary trial has \(d=0,\ x\to\delta_*\). Equation~\eqref{eq:support}
gives \(A(z)\le\min(zU,(1-z)\delta_*)\), hence
\[
 c\le\frac{U\delta_*}{U+\delta_*}.
\]
The following bounds suffice since \(U/(U+\delta_*)\) is then at
most \(3/4\) and \(1691/2151\), respectively, both below
\(0.792<r\).
\[
 \begin{array}{c|cc}
 v&\text{strict lower bound on }\delta_*&U\\ \hline
 1&0.0021&0.00630\\
 3&0.0092&0.03382
 \end{array}
\]

Here are details of the certificate. Write \(D_i'=MT_i\) for the
integer matrices and \(B_0=[D_0'\one,D_1'\one,D_2'\one]\).
Unnormalized stationary rows for the carry transition \(\sum T_i\)
are, by multiplication,
\[
 (3,4,5,4,4,5,4,3),\qquad(45,98,217,216,216,217,98,45).
\]
Adding an independent incoming carry and then forgetting the last
carry each change entropy by at most \(\log8\). The stationary trit
entropy rate is therefore \(h_1\), at most the conditional entropy
after ten trits. For each ten-trit history \(w\) take
\((a_1,a_2,a_3)=\pi D'_w B_0\) with the corresponding row above and
\(W=\sum a_i\). For each entry \(y\) set \(e=3y-W\). Sum
\[
 \left\lfloor\frac{10^{10}e^2(3W-e)}{18W^2}\right\rfloor
\]
over all entries and histories. The totals for \(v=1,3\) are respectively
\(2867321343428433\) and \(912194158623280996629\).
Divide by \(10^{10}M^{11}\sum_i\pi_i\) for lower bounds on \(\delta_*\).
This uses \((1+x)\log(1+x)\ge x+x^2/2-x^3/6\), by the sign of the
fourth derivative, in the divergence of the next trit from uniform.

For the reverse direction take \(l=16,18\) respectively. For
\(0\le u<3^l\) use its \(l\) trits, least significant first, as \(w\)
and take the row \(e_0D'_wB_0\) in the preceding notation. The next
reverse divergence is \(-\frac13\log X\), with \(X=27a_1a_2a_3/W^3\).
An incoming carry \(i\) replaces \(u\) by \(u-i\bmod 3^l\), permuting
the next trit if the subtraction wraps. Given any more remote history,
the actual next law is a posterior mixture of these eight laws. By
convexity we must take the maximum over the eight shifts \emph{before}
averaging over the uniform window.

For reproducibility the following integer recurrence specifies both the
order and rounding of the sum. Use \(S=10^6\),
\(b_i=\lfloor Sa_i/W\rfloor\) and
\[
 E_u=S-\lfloor27 b_1 b_2 b_3/S^2\rfloor,\qquad
 J(p)=\lfloor p/4\rfloor+\lfloor pS/(2S-p)\rfloor+
              \lfloor pS/(4(S-p))\rfloor+3 .
\]
For \(E_u\le p<S\), \(1-p/S\le X\). The two-panel trapezoid upper
bound on the integral of \(1/x\) from \(1-p/S\) to 1 gives
\(-\log X\le J(p)/S\). All trit probabilities are at least \(1/8\),
so \(E_u<S\). The following recursion starts with \(V=B_0,j=l\),
total zero and seven zeros in a queue.
\begin{quote}\small
\(\mathrm{Visit}(V,j)\)\\
\(\quad\)If \(j>0\), call \(\mathrm{Visit}(D'_d V,j-1)\) for
\(d=0,1,2\) in order and return.\\
\(\quad\)Use row zero of \(V\) to form \(E_u\) as above.\\
\(\quad\)Add \(J(\max(E_u,\text{seven queued values}))\) to the total.\\
\(\quad\)Drop the oldest value and append \(E_u\).
\end{quote}
This visits residues in increasing integer order since the outermost
trit enters the matrix product last. The totals are
\(812464484669\) and \(39295608071146\).
Pay \(70S\) extra for the first seven windows to cover wraparound,
using \(X\ge27/8^3\). Dividing the augmented totals by \(3S\,3^l\)
gives respectively less than \(0.006292\) and \(0.033810\).
The chain rule for divergence under
uniform histories gives the same bounds per digit in the limit since
the first \(l\) terms cost \(O(l)\). This proves the strict test.
\end{proof}

\subsection{A planar comparison}

For \(0<s<\log4\) let \(\bar p_m\) be the shifted residue law.
On a \(3^m\)-by-\(4^m\) grid independently retain each cell of column
\(i\) with probability \(e^{ms}\bar p_m(i)/4^m\), repeating independently
at retained cells. The log moment of the expected column counts,
divided by \(m\), tends uniformly on \([0,1]\) to \(J_s(z)=zs+p(z)\)
by the terminal carry bound and \eqref{eq:phi}. The random carpet
formulas of Gatzouras and Lalley \cite{GL} as stated in \cite[(1.2) and the
following display]{BF} apply with \(m_1=4^m,\ m_2=3^m\) in their
notation. The offspring mean is \(e^{ms}>1\). Each column has positive
probability of multiple retained cells since every residue occurs,
and the retained subcarpets are independent copies. Conditional on survival for each
\(m\), the deterministic values of \(a\) times the dimensions tend to
\[
 r s+(1-r)\min_{[0,1]}J_s\quad\text{for box},\qquad
 \min_{[r,1]}J_s\quad\text{for Hausdorff}.
\]
Capping the first number at \(a\) gives \(a-L_1(s,0)\) by
\eqref{eq:iteration}. Proposition~\ref{prop:second} separates that
answer from the actual projected box value at \(s=a\). The second
number is at least \(a\) exactly when \(J_s(r)\ge a\), by convexity
and \(J_s(0)=a\).
Section~\ref{sec:haus} proves the corresponding capped Hausdorff
formula for the scalar tree itself.

\section{Transit through the critical point}\label{sec:phase}

We prove the periodic assertion in Theorem~\ref{th:crit}. Write
\(\delta=s_c-s>0\), \(u=t-t_*\). Locally the maximizing \(z\) in \(I\)
is \((p')^{-1}(t)\). Hence \(I'(t_*)=r\), \(I''(t_*)=1/p''(r)\).
In \(u\) coordinates one step adds
\[
 h_\delta(u)=\delta+\psi(u),\qquad
 \psi(u)=G(t_*+u)-t_*-u=\beta u^2+\gamma u^3+O(u^4),
 \qquad \beta=\frac1{2r p''(r)} .
\]
Here \(\psi\) is analytic, \(h_\delta\asymp\delta+u^2\),
\(|h_\delta'|\le C|u|\), \(|h_\delta''|\le C\) on a fixed small
interval. Put \(D=\pi/\sqrt{\beta\delta}\).

\subsection{A normalized time coordinate}

Use the corrected density and its one-step error
\[
 W_\delta'(u)=\frac1{h_\delta(u)}+
                   \frac{h_\delta'(u)}{2h_\delta(u)},\qquad
 E_\delta(u)=\int_u^{u+h_\delta(u)}W_\delta'(v)\,\dd v-1 .
\]
Then \(|E_\delta(u)|\le C h_\delta(u)\). In fact, for \(h=h_\delta(u)\)
and \(0\le x\le1\),
\(h_\delta(u+xh)/h=1+xh_\delta'(u)+O(h)\). Since
\((h_\delta')^2=O(h)\), the two integrals contribute
\(1-h_\delta'(u)/2+O(h)\) and \(h_\delta'(u)/2+O(h)\).
The errors sum to at most a constant times the distance traversed.

Normalize the two primitives at \(\delta=0\) by
\[
 W_0(u)=-1/(\beta u)+(1-\gamma/\beta^2)\log|u|+O(u).
\]
Uniformly for \(l<0<d\) in compact subintervals of the two local sides,
\begin{equation}\label{eq:int}
 \int_l^d W_\delta'(u)\,\dd u
   =D+W_0(d)-W_0(l)+o(1).
\end{equation}
Indeed put \(H=\delta+\beta u^2\). Subtract \(1/H-\gamma u^3/H^2\)
from \(1/h_\delta\). The remainder is bounded by
\(C(u^4/H^2+u^6/H^3)\le C'\) and converges off zero. The first term
integrates to \(D-1/(\beta d)+1/(\beta l)+o(1)\).
The odd term cancels on the symmetric part and contributes
\(-(\gamma/\beta^2)\log(d/|l|)+o(1)\).
The correction integrates to half the endpoint log ratio of
\(h_\delta\). Dominated convergence on the remainder gives exactly
the normalization in \eqref{eq:int}.

\subsection{Matching the entrance and exit}

Write \(F(u)=u+\psi(u)\). Define on the small negative and positive
sides respectively
\begin{equation}\label{eq:coords}
 \begin{aligned}
 A_-(u)&=W_0(u)+\sum_{j\ge0} E_0(F^j u),\\
 R(t_*+u)&=W_0(u)-\sum_{j\ge1} E_0(F^{-j}u).
 \end{aligned}
\end{equation}
Forward iterates on the left and inverse iterates on the right tend
to zero. Absolute convergence and continuity follow from the step-length
bound, uniformly on compact subintervals. Thus \(A_-(Fu)=A_-(u)+1\)
and \(R(Gt)=R(t)+1\) locally.

We need regularity on the outgoing side. The germ
\(E_0(u)=W_0(Fu)-W_0(u)-1\) extends holomorphically across zero and is
\(O(u^2)\). The pole parts cancel, the log difference uses
\(\log(F(u)/u)\), and the order follows from the real estimate.
In \(w=1/u\) coordinates the inverse germ advances by
\(\beta+O(1/w)\). In a sufficiently far right half-plane its real part
increases by at least \(\beta/2\) at every step. The correction series
in \(R\) therefore converges holomorphically there and is
\(O(1/\Re w)\), by summing \(C(\Re w+j\beta/2)^{-2}\).
On a disk of radius \(u/2\) about a small positive \(u\) it is
\(O(u)\), so its derivative is \(O(1)\) by Cauchy's estimate.
Consequently \(R\) is strictly increasing locally.

On \((t_*,\infty)\) the map \(G\) is an increasing homeomorphism
onto itself with \(G(t)>t\), by \eqref{eq:aff} and strict increase
of \(I\) there. Extend \(R\) by \(R(t)=R(G^{-j}t)+j\) for large \(j\).
This defines a continuous strictly increasing function. It is real
analytic \emph{across} \(t_+\). Indeed all strict preimages of \(t_+\)
lie between \(t_*\) and \(t_+\), where \(G\) is analytic with positive
derivative. A fixed finite string of local inverse branches works
throughout a neighborhood of \(t_+\).

Choose \(k\) fixed so \(t_k^c=G^k(-s_c)\) is in the local left region,
and put \(A_{\rm in}=A_-(t_k^c-t_*)-k\), independent of larger choices.
With \(M=M_s\) we claim
\begin{equation}\label{eq:match}
 M-D=R(t_M)-A_{\rm in}+o(1).
\end{equation}
First \(M\to\infty\) by convergence at every fixed iterate to the
critical orbit. By \eqref{eq:exit}, \(t_M\) lies in
\([t_+,G(t_+)+o(1)]\). Choose \(J\) fixed so that \(G^{-J}\) takes
a slightly enlarged exit interval into a compact part of the local
right side. Continuity of the finitely many inverse steps gives
\(t_{M-J}=G^{-J}(t_M)+o(1)\), uniformly there. With \(u_i=t_i-t_*\)
sum \eqref{eq:int} along the crossing from \(k\) to \(M-J\) to get
\[
 M-J-k+\sum_{i=k}^{M-J-1}E_\delta(u_i)
   =D+W_0(u_{M-J})-W_0(u_k)+o(1).
\]
The error sum equals
\[
 \sum_{j\ge0}E_0(F^j u_k)+
 \sum_{j\ge1}E_0(F^{-j}u_{M-J})+o(1).
\]
To verify this, keep the first and last \(K\) terms, which agree
up to \(o(1)\) for fixed \(K\) by continuous dependence on compact
endpoint ranges. The middle sum is bounded in absolute value by
\(C(u_{M-J-K}-u_{k+K})\). Its limsup tends to zero as \(K\to\infty\)
by uniform convergence to zero of the corresponding critical iterates
on those compact ranges. The two series tails obey the same length
estimate. Substitution in \eqref{eq:coords} gives \eqref{eq:match},
in particular \(M=D+O(1)\).

\subsection{Why the amplitude varies}

Put \(y_+=R(t_+)\). On \([y_+,y_++1]\) define
\[
 B(y)=\frac{1-r}{a}\,r^{y-A_{\rm in}}\big(R^{-1}(y)-Q_c\big).
\]
The endpoints agree since \(G(t_+)-Q_c=(t_+-Q_c)/r\). Extend
periodically. By \eqref{eq:planes} the result is positive and bounded
away from zero. Equations~\eqref{eq:exit} and \eqref{eq:match} imply
\[
 \frac{a-v_s(0)}{a r^D}=B(R(t_M))+o(1)=B(A_{\rm in}-D)+o(1).
\]
Here \(R(t_M)\) is within \(o(1)\) of the defining interval, and the
last step uses that \(M\) is integral.

If \(B\) were constant, \(R(t)=C-\log(t-Q_c)/\log r\) throughout
\([t_+,G(t_+)]\). Analyticity across \(t_+\) extends this identity
a little to its left. There \(G(t)\) is inside the displayed interval,
so \(R(Gt)=R(t)+1\) would imply \(G(t)-Q_c=(t-Q_c)/r\), contradicting
strict inequality below \(t_+\) in \eqref{eq:aff}. This proves
\eqref{eq:period} with \(\cP(x)=B(A_{\rm in}-x)\).
Every phase occurs along a sequence \(D=j+\theta\), since mixing
adjacent offspring counts realizes any required mean. In particular,
\[
 \lim_{s\uparrow s_c}\sqrt{s_c-s}\log(1-v_s(0)/a)
       =-\pi|\log r|\sqrt{2r p''(r)}.
\]
No numerical lower bound on the oscillation is needed.

There is also a finite-depth consequence. For \(h\ge1\), the equation
\(t_h(s)=Q_s\) has a unique solution \(s_h\in(a,s_c)\) at zero
penalty. The difference decreases strictly with \(s\), is positive
at \(a\) by Proposition~\ref{prop:second}, and is negative at \(s_c\).
By \eqref{eq:aff} the roots increase to \(s_c\) and \(N(s_h)=h+1\).
The strict inequality in the definition of \(N\) matters at a root.
In fact the same coordinates give a shift in the finite-depth law.
At \(s=s_h\) write \(M=M_{s_h}\). Since \(M-h=O(1)\) and
\(t_h=Q_{s_h}\to Q_c>t_*\), continuous dependence for this bounded
number of steps gives
\[
 R(t_M)=R(G^{M-h}(Q_c))+o(1)=R(Q_c)+M-h+o(1).
\]
Consequently \eqref{eq:match} gives
\(D(s_h)=h+A_{\rm in}-R(Q_c)+o(1)\), and inversion yields
\[
 s_c-s_h=\frac{2\pi^2r p''(r)}{(h+A_{\rm in}-R(Q_c))^2}
          +o(h^{-3})
        =\frac{2\pi^2r p''(r)}{h^2}+O(h^{-3}).
\]
This quantifies the failure of any fixed number of global tests to
locate the threshold. Compare the inverse-square order in
\cite[Corollary 2.3(iv)]{BK} for individual carpets.

\section{Hausdorff dimension at a fixed slope}\label{sec:haus}

The box optimization may select a fresh profile at each terminal
resolution. A measure giving a Hausdorff lower bound must work at
successive resolutions. For a single repeated block law \(R\), put
\(h=H_m(R)\), \(d=D(R\Vert p_m)/m\). The relevant rate is
\begin{equation}\label{eq:station}
 b_m=\max_R\min\{s-d,\ r(s-d)+(1-r)h\}
     =\min_{r\le z\le1}\{zs+\phi_m(z)\}.
\end{equation}
Indeed the two-test separation argument mixes to
\(z(s-d)+(1-z)h\), uniquely maximized at the \(z\)-tilt.
To see that this tilt at a minimizing \(z\) works for both tests,
take any primal optimizer, which exists by compactness. Its mixed
value is at least \(b_m\) and at most the dual optimum \(b_m\).
Uniqueness identifies it with the tilt, including at the endpoints.
Write \(b_\infty=\lim_m b_m\), using \eqref{eq:phi}.

\subsection{An upper bound at all scales}

Let \(K\) be the planar ray set before projection. Suppose with positive
probability \(\Hdim K>\beta/a\), with \(\beta>0\).
By Frostman's lemma on these trees there is a probability on \(K\)
bounding ball masses at radii \(3^{-n}\) by \(C e^{-\beta n}\) for
all \(n\), with \(C\) possibly random.

Fix \(m\), take \(n=mj\), \(k=m\lfloor rj\rfloor\), and denote the
successive slow block integers by \(B_i\). Points from a prescribed
prefix of length \(n\) have diameter \(O(3^{-n})\). The same holds
when only the length \(k\) prefix and \(B_{\lfloor rj\rfloor+1:j}\)
are prescribed, with a constant depending on \(m\), since
\(4^{-k}=O_m(3^{-n})\). At each terminal length \(mL\) one can
therefore weight vertices by a probability giving mass at most
\(C_m e^{-\beta n}\) to each group of either kind for every \(j\le L\).
Assign each planar point to the first compatible vertex at
length \(mL\) in a fixed order. The descendant compact sets give a
Borel partition after tie breaking. The existence of such finite
weights for all \(L\) is a countable intersection of finite-tree
events. Taking the union over integer constants shows that some
\(C_m\) works with probability bounded below by \(p_0>0\) for all
\(L\), without needing a measurable choice of Frostman measures.

Choose feasible weights for each successful finite tree, zero otherwise.
Average their word masses and normalize to a probability \(Q_L\).
A group with specified prefix \(u\) can contribute only if the prefix
occurs. Its expected number is \(e^{s|u|}P(u)\). Thus each of the
two group probabilities is at most
\(C_m p_0^{-1}e^{-\beta n+s|u|}P(u)\), with the respective prefix.
Average negative logs under \(Q_L\). For the marginal law \(R_i\)
of \(B_i\) let \(d_i,h_i\) be its divergence and entropy per letter, and put
\(\bar d_j=j^{-1}\sum_{i\le j}d_i\), likewise \(\bar h_j\). As in
Section~\ref{sec:cap}, with \(l=\lfloor rj\rfloor\) we obtain
\begin{align*}
 \beta&\le s-\bar d_j+O_m(1/j),\\
 \beta&\le (l/j)(s-\bar d_l)+\bar h_j-(l/j)\bar h_l+O_m(1/j).
\end{align*}
Zero-length products are taken as zero. All entries are bounded
independently of \(L\).

Average these inequalities over \(j\le L\) with weights proportional
to \(1/j\). In this average \(\bar d_l\) and \(\bar d_j\) differ by
\(O_m(1/\log L)\), and likewise for entropy. Indeed, extend a running
mean to \(x\ge1\) by the value at \(\lfloor x\rfloor\). The integral
with \(\dd x/x\) of its difference at \(x,rx\) has bounded end terms
by substitution, and the sum differs by \(O(1)\) since adjacent means
differ by \(O(1/j)\). Mix the resulting inequalities with any
coefficient \(z\in[r,1]\) on \(s-\bar d\). Each individual block then
contributes at most \(zs+\phi_m(z)\) by \eqref{eq:station}. Let
\(L\to\infty\), then \(m\to\infty\). This proves
\(\Hdim K\le b_\infty/a\) almost surely, hence the upper bound in
\eqref{eq:H} simultaneously for the linear images.

\subsection{One law and an energy estimate}

Fix \(0<\beta<\min(a,b_\infty)\). Choose \(m\) large and a single
maximizing tilt in \eqref{eq:station} so that
\(\min(a,b_m)-\epsilon_m>\beta\). Use the infinite product \(Q\)
of its lifted blocks. In \eqref{eq:joint} at zero penalty the
unadjusted rate \(a-C(u)\) is affine on \([0,r]\) and \([r,1]\),
taking the three values \(a,r(s-d)+(1-r)h,s-d\) at their endpoints.
Thus for \(n\) a multiple of \(m\), Lemma~\ref{lem:six} gives a
summable bound on failure of
\[
 Q(U_k,Y_n)\le P(U_k)e^{sk-\beta n}\qquad(0\le k\le n)
\]
at the sampled atoms, for all sufficiently large \(n\). The starting
scale may depend on the slope.

We need a uniform positive probability for a successful subtree even
when its effective slope is very small. First impose only the leaf
tests for all large multiples of \(m\), discarding at most \(1/4\)
of the mass. These tests are independent of slope, since the leaf
already determines \(Y_n\). Next for the given \(\lambda\) impose the
joint tests for all large multiples, discarding at most another \(1/4\).
Call the restricted infinite measure \(F\). Every atom meeting the
restriction satisfies its original test. Absorbing finitely many scales
and using the preceding multiple of \(m\) for intervening prefixes gives
\begin{equation}\label{eq:infinite}
 \begin{aligned}
 F(U_k=u)&\le C P(u)e^{(s-\beta)k} &&(k\ge0),\\
 F(U_k=u,Y_n=y)&\le C_\lambda P(u)e^{sk-\beta n}
         &&(0\le k\le n,\ m\mid n).
 \end{aligned}
\end{equation}
Here \(F(\Omega)\ge1/2\) and the first constant is independent of slope.
Indeed shortening \(u\) by fewer than \(m\) letters costs at most
\(P_{\min}^{-m}\) in the prefix bound, since \(s\ge b_m>\beta\).
The joint estimate uses the fixed grid at scale \(n\), without
conditioning on a later success.

At terminal depth \(L\) a multiple of \(m\), put mass
\(F(U_L=w)/(\rho^L P(w))\) at \(X_L\) for each particle \(w\), counting
repetitions. Denote this random measure by \(\nu_L\) and its mass by
\(N_L\). The prefix estimate and the pair calculation of
\eqref{eq:mom} give
\[
 \E N_L\ge1/2,\qquad
 \E N_L^2\le C'\sum_{k\ge0}e^{-\beta k}<\infty
\]
uniformly also in slope. Indeed for a split at \(k\) the expected
partner weight given the first line is at most
\(C\rho^{k-L}e^{-\beta k}\), with the diagonal handled at \(k=L\).

For \(n\le L\), \(m\mid n\), two positions within \(3^{-n}\) have
their \(Y_n\)'s within \(O_\lambda(1)\) cells by the tail bound.
For a split at \(k<L,\ k\le n\), conditional on a first line
with prefix \(u\) and cell \(y\), the expected partner weight
contributing to this event is at most
\[
 \frac{\sum_{|y'-y|\le C_{0,\lambda}} F(U_k=u,Y_n=y')}
      {\rho^L P(u)}
 \le C_{1,\lambda}\rho^{k-L} e^{-\beta n}.
\]
Multiply by the mean first weight \(F(\Omega)\rho^{-L}\) and the
expected pair count \(c\rho^{2L-k}\). For \(k>n\) use the prefix
estimate instead, giving \(O(e^{-\beta k})\) per split. The diagonal
costs \(O(e^{-\beta L})\) by the same prefix bound. It follows that
\begin{equation}\label{eq:energy}
 \E(\nu_L\times\nu_L)\{|x-y|\le3^{-n}\}
 \le C'_\lambda\left[(n+1)e^{-\beta n}
                   +\sum_{k>n}e^{-\beta k}\right].
\end{equation}
For any \(0<\alpha<\beta/a\), summing the geometric scales in
\eqref{eq:energy} bounds uniformly in \(L\) the expected energy with
kernel \(\min(3^{\alpha L},|x-y|^{-\alpha})\). In detail, this
kernel is bounded by
\[
 1+3^{\alpha m}\sum_{\substack{0\le n\le L\\m\mid n}}
             3^{\alpha n}\one_{\{|x-y|\le3^{-n}\}} .
\]
The \(n=0\) term is controlled by the mass second moment and the
remaining sum in expectation by a constant times
\(\sum_n(n+1)e^{-(\beta-\alpha a)n}\).
By Paley--Zygmund there is a slope-independent \(p_1>0\) for which
\(N_L\ge1/4\) has probability at least \(2p_1\). Markov's inequality
permits imposing also an upper energy bound depending on \(\lambda\)
with probability of joint success at least \(p_1\).

With probability at least \(p_1\) there are infinitely many successful
lengths, by the probability bound on the limsup. Normalize on this
subsequence and take a weak limit in the common compact interval.
Every path extends, hence the limit is supported on \(K_\lambda\).
Testing first with each fixed continuous truncated kernel and then
increasing the truncation gives finite \(\alpha\)-energy. Thus
\(\Hdim K_\lambda\ge\alpha\) with probability at least \(p_1\).
At generation \(j\), conditionally independent subtrees have the
same success lower bound at slope \(\lambda(3/4)^j\). The chance
of no success is at most \(\E(1-p_1)^{Z_j}\to0\).
Taking countably many \(\alpha,\beta\) proves \eqref{eq:H} for the
specified slope.

\subsection{When one law loses dimension}

For \(s\le h_1\) the minimum of \(zs+p(z)\) is at 1 on \([r,1]\),
so both rates equal \(s\). For \(s\ge s_c\) both capped rates equal
\(a\). If \(h_1<s<s_c\), take minimizing parameters \(z_m\) in
\eqref{eq:station}. By uniform convergence and strict convexity,
\(z_m\to z_0\in[r,1)\). The maximizing block tilts have divergence
per letter tending to
\[
 d_*=(z_0-1)p'(z_0)-p(z_0)>0
\]
by the strict tangent inequality and convergence of derivatives
on interior compact sets (sandwich by secants). The constant profile
has loss \(\ell_m=a-b_m\to\ell>0\) for large \(m\). Indeed its interior
costs are \(r^i\) times the first interior cost and the leaf has cost
\(a-s+d\). Use this tilt just on shells \(0,\ldots,h-1\), and the
ordinary law thereafter. Every retained nonroot cost drops by \(r^h d\)
by \eqref{eq:shell}. The omitted costs are at most \(w_h(a+|b_s|)\).
Fix \(h\) making this less than \(\ell/2\), then send \(m\to\infty\).
The resulting loss is strictly less than \(\ell\).
Explicitly, the limiting box loss is at most
\(\max\{0,\ell-r^h d_*,\ell/2\}<\ell\).
Intersecting the planar upper bound with the common event of
Section~\ref{sec:real} now gives, for every nonzero slope at once,
\[
 \Bdim K_\lambda-\Hdim K_\lambda
 \ge (v_s(0)-b_\infty)/a>0.
\]
For any prescribed slope equality in this bound holds almost surely
by the energy argument. By \eqref{eq:planes}
the interval contains \(\log3\) and no other log integer above zero.
For \(s\ge-p'(r)\) the minimum in \eqref{eq:H} occurs at \(r\).
Since \(-p'(r)<s_c\), its deficit just below \(s_c\) is
\(r(s_c-s)/a\), completing Theorems~\ref{th:main} and \ref{th:crit}.

\section{Prescribed and typical images of a deterministic carpet}\label{sec:det}

In this section reset the bases to integers \(2\le m<M\), and put
\(a=\log m,\ b=\log M,\ r=a/b,\ w_j=(1-r)r^j\).
Use a nonempty digit set \(\DF\subset\{0,\ldots,m-1\}\times
\{0,\ldots,M-1\}\) with positive law \(P\). Repeat \((A,B)\sim P\)
independently, forming
\[
 x=\sum_{i\ge1}m^{-i}A_i,\qquad y=\sum_{i\ge1}M^{-i}B_i.
\]
For a scalar \(F\) let \(H_q(n)\) be the entropy of \(F(x,y)\) at
mesh \(m^{-n}\). The following comparison exhibits the same ordered
optimization as in the branching calculation, with a different
realization argument.

For a law \(\nu\) on \(\DF\) let \(h(\nu)=H_\nu(A)\) and
\(\ell(\nu)=H_\nu(B\mid A)\). With a sequence of laws \(\nu_j\) put
\[
 R_j=h(\nu_j)/a+\ell(\nu_{j+1})/b,\quad
 \kappa=q/(1-q),\quad
 C=\frac{\kappa}{a}\sum_{j\ge0}w_j D(\nu_j\Vert P).
\]
For \(0\le q<1\) define
\begin{equation}\label{eq:LU}
 \begin{aligned}
 L&=\max_{\nu_\bullet}\left\{\sum_{j\ge0}w_j\min(1,R_j)-C\right\},\\
 U&=\max_{\nu_\bullet}\left\{\min_{0\le k\le\infty}
            \left(1-r^k+\sum_{j\ge k}w_j R_j\right)-C\right\}.
 \end{aligned}
\end{equation}
The inner minimum is over integers and the limit value 1.
Uniform geometric tail bounds give attainment.

\begin{theorem}\label{th:carpet}
Suppose \(r\) is irrational and \(F\) is \(C^1\) on the square with
both partial derivatives bounded away from zero in absolute value.
Then
\[
 L\le\liminf_n H_q(n)/(na)\le\limsup_n H_q(n)/(na)\le U .
\]
At zero \(L=U\) for every digit set and this value is both the box
and the packing dimension of the image. For positive \(q<1\) equality
\(L=U\) holds, in particular, if each conditional vertical law is
uniform and the column probabilities are nondecreasing with column
size. The Shannon limit is \(\min(1,h(P)/a+\ell(P)/b)\).

For fixed \(P\), even without irrationality, for Lebesgue almost
every \(c\) the map \(F=x+cy\) satisfies
\(\lim_n H_q(n)/(na)=U\) simultaneously for \(0\le q<1\).
\end{theorem}

\begin{proof}
Work first with words truncated at \(n\), which changes the entropies
by \(O_F(1)\) by the coupled label bound. For any finite observation
\(Y\) with reference law \(P^n\),
\begin{equation}\label{eq:gibbs}
 H_q(Y)=\max_Q\{H_Q(Y)-\kappa D(Q\Vert P^n)\}.
\end{equation}
Indeed at fixed output law the original conditional words minimize
divergence. Optimization on outputs is the log-sum identity using
the normalized \(q\)-power, also for \(q=0\).
Expose the label
\(T_i=(A_{1:i},B_{1:\lfloor ri\rfloor})\). Each label meets
\(O_F(m^{n-i})\) output cells. Thus \(H_Q(Y)\) is bounded by
\((n-i)a+O_F(1)\) plus the sum of the marginal horizontal entropies
through \(i\) and the marginal conditional vertical entropies through
\(\lfloor ri\rfloor\). At \(i=\lfloor nr^k\rfloor\) average the
marginal laws on each shell \((nr^{j+1},nr^j]\). Entropy and conditional
entropy are concave and divergence is convex. The divergence chain
rule and \(w_{j+1}=rw_j\) give \(U\), with rounding cost
\(O(1+\log n)\) before division by \(n\), since only that many shells
have length at least one. The same argument with \(Q=P^n\) and
the exterior depths gives the Shannon upper bound.

For the lower bound use independent letters of an eventually constant
shell profile. These profiles approximate both extrema by the uniform
tail bounds. For the nested labels \(Y_i\) at mesh \(m^{-i}\),
\[
 H_Q(Y_{k+H}\mid Y_k)\ge H_Q(Y_{k+H}\mid T_k)-O_F(1)
\]
since \(T_k\) leaves boundedly many coarse cells. Take multiples \(k\)
of fixed \(H\) inside a fixed finite number of shells, omitting boundary
windows on either list. In shell \(j\) the fresh \(H\) horizontal digits
have law \(\nu_{j,A}\). The next \(\lfloor rH\rfloor\) vertical digits
after \(\lfloor rk\rfloor\) have laws \(\nu_{j+1}(B\mid A)\) given their
already exposed horizontal partners, disjoint from the fresh list
for large \(n\).

After translation and scaling by \(m^k\), linearize the observation as
\[
 u X+v M^{\{rk\}}Y ,
\]
where \(X,Y\) are the fresh finite radix sums from the two lists.
The error is \(O_F(m^{-H})\). Indeed, choose a fixed initial length
\(K(H)\) by uniform continuity of the gradient so its variation
throughout each such cylinder is at most \(m^{-H}\). Use derivatives
\(u,v\) at its corner, integrating along the segment from the exposed
prefix corner to the point. The scaled unexposed rectangle has bounded
diameter and discarded tails cost \(O_M(m^{-H})\). For fixed \(H\)
and sufficiently large \(n\) the initial letters are known given \(T_k\)
and independent of the conditioning horizontal partners. Their joint
law is constant along the run.

For the product of fresh lists, require every pair of prefixes of
lengths \(i,\lfloor ri\rfloor\) to have conditional probability at most
\(C\exp(-iaR_j+\epsilon H)\). The centered maximal inequality used
in Lemma~\ref{lem:smooth} gives mean excluded mass \(o(1)\) as
\(H\to\infty\). Each square at scale \(m^{-i}\) meets boundedly many
such rectangles. Lemma~\ref{lem:local} and rotation by \(rH\) give
at least \(aH\min(1,R_j)-o(H)\) in mean per window along a run.
Take \(n\to\infty\), then \(H\to\infty\), then include arbitrarily
many shells. The chain rule and \eqref{eq:gibbs} give \(L\).
Using the original constant profile gives the Shannon assertion.

\paragraph{Equality by ordered multipliers.}
Put
\[
 \phi(u,v)=\max_\nu\{u h(\nu)+v\ell(\nu)-\kappa D(\nu\Vert P)\},
 \quad
 B(\lambda)=\sum_{j\ge0}w_j
 \left(1-\lambda_j+\frac{\phi(\lambda_j,\lambda_{j-1})}{a}\right),
 \quad \lambda_{-1}=0 .
\]
Then
\begin{equation}\label{eq:multipliers}
 L=\min_{0\le\lambda_j\le1}B(\lambda),\qquad
 U=\min_{0\le\lambda_0\le\lambda_1\le\cdots\le1} B(\lambda).
\end{equation}
The local minima in \(L\) give free multipliers, while a mixture of
prefix tests has \(\lambda_j=\Prob(k\le j)\). Interchange the extrema
by the finite convex separation argument of Theorem~\ref{th:cuts}
with signs reversed, first truncating the sum with uniform error
tending to zero. The finite multiplier polytopes are convex hulls of
their zero-one choices, as seen by thresholding at a common uniform
number. The maximization over each input law then separates since
\(w_{j-1}/b=w_j/a\).

If \(\phi\) has decreasing differences, meaning
\(\phi(u',v)-\phi(u,v)\) is nonincreasing in \(v\) for \(u'>u\),
the unrestricted minimum is attained in order. In fact the continuous
minimum remaining cost \(G(v)\) starting with previous multiplier \(v\)
satisfies
\[
 G(v)=\min_{0\le u\le1}
       \{(1-r)(1-u+\phi(u,v)/a)+rG(u)\}.
\]
Continuity follows by uniform convergence from finite horizons.
The largest minimizer is nondecreasing in \(v\), since any advantage
of a larger choice persists when \(v\) increases. Starting at zero
and iterating gives an ordered sequence attaining the minimum by
the vanishing discounted remainder.

For uniform conditionals with column sizes \(N_i\), the maximizing
conditionals may again be taken uniform. The maximizing column masses
for \(u+\kappa>0\) are
\(\pi_i\propto P_A(i)^{\kappa/(u+\kappa)}N_i^{v/(u+\kappa)}\).
Differentiating the log sum gives \(\partial_u\phi=H(\pi)\) and
\(\partial_v\partial_u\phi=-\operatorname{Cov}_\pi(\log\pi_i,\log N_i)/
(u+\kappa)\). The covariance is nonnegative under the hypothesis,
by the two-independent-draw formula. At \(q=0\) the reference law
drops out entirely and uniform conditionals maximize for any support.
Use continuity at the boundary. At zero the grid count on the support
agrees up to bounded factors with the count on the full compact image,
since the positive cells' closures cover that image. Each relatively
open piece contains the image of a cylinder and the map composed with
its affine contraction still satisfies the hypotheses. The Baire
argument of Section~\ref{sec:real} gives packing dimension.

\paragraph{Averaging linear slopes.}
The upper estimate by \(T_i\) required only a Lipschitz map and works
for rational \(r\) as well. For the lower estimate we now integrate
over physical slopes \(c\), with no rotation argument. We use a symbolic
mass on words. For fixed \(q\) take an eventually constant profile
approximating \(U\), with product law \(Q\) and bracket minimum \(V\)
in \eqref{eq:LU} before the divergence. At every \(i\), the means of
\((n-i)a-\log Q(T_i)\) are at least \(naV-O(1)\), by linear
interpolation between the geometric depths, with bounded rounding
errors for a fixed finite profile. All these scores exceed
\(n(aV-\epsilon)\) simultaneously on a set of \(Q\)-mass tending to
one, by Hoeffding's inequality for bounded independent summands and
a union bound. Require also
\(\log(Q/P^n)\le D(Q\Vert P^n)+n\epsilon\) there.
Call the restricted measure multiplied by \(e^{n(aV-\epsilon)}\)
\(f\). Then \(f(T_i=t)\le m^{n-i}\). Any sup ball of radius \(m^{-i}\)
meets boundedly many prefix rectangles, giving the same bound up
to a constant for \(f\) on that ball.

Average \(c\) on a bounded interval. For each word the expected
\(f\)-mass sharing its projected cell is \(O(n+1)\), by summing the
linear collision estimate \(C\min(1,m^{-n}/l)\) over the same annuli
as in Lemma~\ref{lem:local}, using the ball bound at the innermost
scale. Therefore for almost every slope, eventually the words with
cell mass above \(n^4\) have \(Q\)-mass at most \(1/4\), by Markov
and summability. Normalize \(Q\) restricted to the remaining good
words. Its largest output atom is at most \(2n^4e^{-n(aV-\epsilon)}\)
and its divergence is at most \(D(Q\Vert P^n)+n\epsilon+\log2\).
Use \eqref{eq:gibbs}, then countably many approximations and slope
intervals. A countable dense set of orders including zero, monotonicity
of entropy, and continuity of \(U\) in \(\kappa\) give the claimed
simultaneity for the fixed law.
\end{proof}

\subsection{Finite evaluation at order zero}

Use the occupied columns and write
\(\pi_z(i)=N_i^z/\sum_l N_l^z,\ h_z=H(\pi_z),\
\ell_z=\sum_i\pi_z(i)\log N_i\).
If \(\log\sum_iN_i^r\ge a\), the constant law \(\pi_r\) gives dimension
one. For constant counts the answer is
\(\min(1,(h_0+r\ell_0)/a)\) by the exterior tests and the uniform law.
Otherwise, in the remaining case start at \(z_0=0\) and solve
\[
 h_{z_j}+r\ell_{z_{j+1}}=a ,
\]
capping \(z_{j+1}\) at 1 and keeping it there once reached. The answer is
\begin{equation}\label{eq:finite}
 \sum_{j\ge0} w_j(h_{z_j}+r\ell_{z_{j+1}})/a .
\end{equation}
Indeed \(h_z+r\ell_z\le\log\sum_iN_i^r<a\), and
\(\ell'_z=\Var_{\pi_z}(\log N_i)>0\). Until the cap each increase
in \(\ell\) is bounded below by \((a-\log\sum N_i^r)/r\).
If \(J\) is the first index at 1, set \(\lambda_j=1\) for \(j\ge J-1\)
and work backwards with \(\lambda_{j-1}=z_j\lambda_j\).
These multipliers are ordered. The profile maximizes each priced term,
and each shell with \(\lambda_j<1\) has \(R_j=1\), the others \(R_j\le1\).
This proves \eqref{eq:finite} by equality of primal and dual values.
The strictly subunit tail forces any optimal multipliers to equal
one there. Indeed, pairing any optimal ordered multipliers with this
profile forces equality in both optimizations, term by term. At each
\(\lambda_j>0\) the unique maximizing column law has parameter
\(\lambda_{j-1}/\lambda_j\). Nonconstant counts make the parameter
identifiable. Starting at \(j=J\), this forces \(\lambda_{J-1}=1\)
even if the last request was exactly 1, and then forces each ratio
backwards. There are \(J\) jumps, counting the jump at depth 1.
The uncapped update is the rate-function iteration of \cite{BK} at
dimension parameter 1, since their rate at \(\ell_z\) is
\(\log(\#\text{columns})-h_z\).

For \(m=3,M=11\) and counts \(4,1\), the probability \(p_j\) of the
larger column starts at \(1/2\) and updates to
\(\min(4/5,(a-H(p_j,1-p_j))/(r\log4))\). The four successive
uncapped requests lie respectively in
\((.6383,.6385),(.6994,.6996),(.7672,.7673),(.8754,.8755)\).
Thus \(J=4\) and \eqref{eq:finite} lies in
\((.99411336,.99411337)\). These enclosures follow by using
\(t=(x-1)/(x+1)\), summing \(2\sum_{i=0}^{139}t^{2i+1}/(2i+1)\)
for each logarithm with error at most
\(2|t|^{281}/(281(1-t^2))\), and propagating endpoints by monotonicity
of binary entropy above \(1/2\). At relative depth \(x\) alone, one
can optimize independently on the two exposed stretches, giving
\(1-x+x((1-r)\log2/a+\log5/b)\). The coefficient of \(x\) inside
the added term exceeds one. Thus minimizing these separate optima
gives one, strictly above the common-law answer.

The required number of geometric tests is unbounded. For \(m=3,M=2^k\)
take counts \(\lceil M^{\log2/\log3}\rceil-1,1\). The uncapped
probability update tends to \((\log3-H(p,1-p))/\log2\), increasing
on \([1/2,2/3]\) with fixed point \(2/3\), while the cap tends to one.
No fixed iterate reaches the cap for all large \(k\).

\subsection{Freely placed depth tests}

The uniqueness calculation has an interpretation even if one may
test arbitrary relative depths \(x\in[0,1]\). In this comparison
allow arbitrary common measurable input laws \(\nu(t)\), with the
test at \(x\) giving
\[
 1-x+\frac1a\left\{\int_0^x h(\nu(t))\,\dd t+
 \int_0^{rx}\ell(\nu(t))\,\dd t-
 \kappa\int_0^1 D(\nu(t)\Vert P)\,\dd t\right\}.
\]
The supremum of the worst test over all depths is \(U\), by averaging
on shells in one direction and piecewise linear interpolation for
shell-constant laws in the other. For finitely many depths one can
average on the intervals they and their \(r\)-multiples delimit.
Separation as in \eqref{eq:multipliers} gives the minimum, over mixtures
\(\sigma\) on the tested depths, of
\[
 \int_0^1\{1-S(t)+\phi(S(t),S(t/r))/a\}\,\dd t,\qquad
 S(t)=\sigma([t,1]),\quad S(t)=0\ \text{for }t>1 .
\]
With \(t=r^j u,\ r<u<1\), this integral is the average of
\(B(\lambda)\) with \(\lambda_j=S(r^ju)\). Equality to \(U\) when
the ordered optimizer is unique forces this same sequence for almost
every \(u\). The tail function is thus determined on every open shell
up to null sets, which determines the measure including its endpoint
masses. The objective is continuous under weak convergence of \(\sigma\)
by convergence of tail functions off the countable atom set and bounded
convergence. Thus even moving lists with fewer than \(J\) atoms have
a strict gap in the nonconstant subcritical case of \eqref{eq:finite},
by compactness of measures with at most a given number of atoms.

At a fixed positive order the unique optimal mixture can have infinite
support. Take uniform column probabilities and uniform conditionals,
\(q=1/2,\ m=3,\ M=8\) and counts \(4,1\). Here
\(h_0+r\ell_0=\log2+\frac13\log3<a\), whereas
\(h_{1/2}+r\ell_{1/2}=\log3-\frac23\log2+\frac49\log3>a\).
Since \(h_z'=-z\ell_z'\) and \(r>1/2\), there is a first root
\(z_*\in(0,1/2)\) of \(h_z+r\ell_z=a\).
The uncapped update from \(z_0=0\) increases strictly to \(z_*\)
by monotonicity and the fixed point equation. Put
\[
 \lambda_{j-1}=\sum_{l=j}^\infty\prod_{k=j}^l z_k\quad(j\ge1).
\]
These multipliers increase strictly to \(z_* /(1-z_*)<1\) and satisfy
\(\lambda_{j-1}=z_j(1+\lambda_j)\), including \(j=0\) with
\(\lambda_{-1}=0\). Hence the profile with columns \(\pi_{z_j}\)
and uniform conditionals maximizes every priced term, and every
\(R_j=1\). Any other optimal mixture must have this maximizing profile
and therefore the same recursion. Bounded solutions are unique by
iteration since \(z_*<1\). There is mass at every \(r^j\) and residual
mass at zero, so no finite list is exact.

\subsection{A positive order and exceptional directions}

The two bounds need not agree. For \(m=3,M=4,\ q=1/2\), take sizes
\(4,1\), uniform conditionals and column masses \(1/5,4/5\).
Let \(p(u,v)\) be the maximizing larger-column probability, with
log odds \((v-1)\log4/(1+u)\). It increases weakly in \(u\), strictly
in \(v\), and lies in \([1/5,1/2]\). For \(p_j=p(\lambda_j,\lambda_{j-1})\),
\[
 w_j^{-1}\partial_{\lambda_j} B
       =H(p_j,1-p_j)/a+p_{j+1}-1 .
\]
With both arguments equal to \(v\) the corresponding expression
increases from negative to positive, with unique zero \(v_*\).
An ordered minimizer of the unrestricted problem cannot have limit
above \(v_*\), since late positive coordinates would have positive
derivative. But if all coordinates are at most \(v_*\), then
\(p_0\le p(v_*,0)<p(v_*,v_*)\) and \(p_1\le p(v_*,v_*)\).
The first derivative is negative at a coordinate below one. Hence
\(L<U\). This comparison leaves the value at slope one undetermined.

\begin{proposition}\label{prop:resonance}
There is a digit law with irrational log ratio for which
\(H_{1/2}(n)/(na)\) fails to converge for a dense \(G_\delta\) set
of linear slopes in \((1/2,1)\).
\end{proposition}
\begin{proof}
Take \(m=2^{100}, M=2^{200}+1\). Give the origin mass \(1-2^{-90}\)
and distribute the rest uniformly over the product of \(2^{80}\)
positive horizontal digits with \(2^{120}\) positive vertical digits,
for instance the first such digits. The ratio is irrational by parity,
\(100/201<r<1/2\). In \eqref{eq:LU} put all mass at the origin
on shell zero and use the uniform product on all earlier shells.
Then \(R_0=1.2r\) and \(R_j=.8+1.2r>1\) for \(j\ge1\).
The bracket minimum is \(2r\), so
\[
 U\ge 1.1r-(1-r)\log(1/(1-2^{-90}))/a>.547 .
\]

Let \(k=\lfloor rn\rfloor,\ d=\lfloor rk\rfloor\).
On \(|c-M^d/m^k|<m^{-n}\), the sum of the horizontal prefix through
\(k\) and the scaled vertical prefix through \(d\) is within one final
mesh of a multiple of \(m^{-k}\). There are \(O(m^k)\) such multiples.
For any word law \(Q\) let \(E,G\) be the expected numbers of nonorigin
letters through \(k\) and after \(k\). Write \(Y\) for the truncated
cell. Counting first the indicators of nonorigin letters and then
the possible digits gives
\begin{align*}
 H_Q(Y)/a&\le 2E+.8G+.01n+O(1),\\
 H_Q(Y)/a&\le k+.8G+1.2(k-d)+.01n+O(1),\\
 D(Q\Vert P^n)/a&\ge .9(E+G)-.01n .
\end{align*}
The first inequality uses that vertical digits after \(k\) have
bounded mesh effect. The second uses the rounded sum and indicators,
then allows all \(2^{120}\) vertical choices for each remaining
nonorigin position through \(k\). It requires no recovery of horizontal
digits from a rounded sum. The last inequality follows by projecting
to the indicators. Weight the first two bounds by \(.45,.55\) and
subtract the third. The \(E\) terms cancel and the \(G\) coefficient
is negative. By \eqref{eq:gibbs} the normalized rate is at most
\(.55[r+1.2r(1-r)]+.02+o(1)\le .46+o(1)\).

The centers \(M^{-\{rk\}}\) are dense in \((1/M,1)\) on every tail,
since \(k\) runs through every integer. Thus the unions of the open
low-rate windows on each tail are dense. By Theorem~\ref{th:carpet}
a dense set of slopes has limit \(U\). A change of slope less than
\(m^{-n}\) changes entropy by \(O(1)\) by bounded grid overlap.
For every \(j\) the union of such neighborhoods at sufficiently large
\(n\ge j\) with normalized rate within \(1/j\) of \(U\) at their
centers is open dense. Intersecting both families proves the assertion.
\end{proof}

\subsection{Recovering the branching optimization from carpet images}

Return to \(a=\log3,\ r=\log3/\log4\) and the probabilities
\eqref{eq:press}. Write \(B=\log(2+2v)\), \(c_m=m^{-1}\log|\supp p_m|\).
For \(0<s\le\log4\) form an auxiliary carpet with column counts
\(e^{mB}p_m(i)\) and bases \(3^k,4^k\), where
\[
 k=\left\lceil m[c_m+r(B-s)]/a\right\rceil,\qquad b_m'=ka/m .
\]
These integer counts fit since \(B\ge s,\ c_m\ge a,\ rs\le a\).
Use uniform probabilities on all pairs, and let \(D_m(z)\) be the
normalized entropy limit for any prescribed \(C^1\) map satisfying
the derivative hypotheses of Theorem~\ref{th:carpet}, at order
\(0\le z<1\). Define
\[
 g(z)=z(a-s)+\lim_m(1-z)b_m'(1-D_m(z)),\qquad g(1)=a-s .
\]
Then for \(0\le\tau\le s\) and \(0\le q\le1\),
\begin{align}
 a-v_s(\tau)&=\max_{0\le z\le1}\{g(z)+\tau z\},\label{eq:gdual}\\
 \max_{0\le\tau\le s}\{q\tau+v_s(\tau)\}
            &=a-\max_{q\le z\le1}g(z).\label{eq:graw}
\end{align}
In particular the second maximization need not be evaluated at \(q\).

To check the limit, set \(y_0=z,\ y_{i+1}=z+(1-z)\lambda_i\)
in \eqref{eq:multipliers}. Substitution of the maximizing probabilities
for uniform pairs gives \((1-z)b_m'(1-D_m(z))\) as the maximum of
\[
 \sum_{i\ge0}w_i\{b_m'(y_{i+1}-z)-B(y_i-z)
                 -y_{i+1}\phi_m(y_i/y_{i+1})\}
\]
over ordered sequences starting at \(z\). Since
\(\sum w_i y_i=(1-r)z+r\sum w_i y_{i+1}\) and
\(b_m'\to a+r(B-s)\), \eqref{eq:phi} identifies \(g(z)\) with the
maximum of the sum in \eqref{eq:ordered} at \(y_0=z\).
The error is uniform in \(z\), also at 1. This proves \eqref{eq:gdual}.
The sum is continuous and concave in the sequence by the perspective
of \(p\), with uniform tails. To minimize
\(a-v_s(\tau)-q\tau\), extend the maximum in \eqref{eq:gdual} to
\(\tau\ge0\) as a definition. Beyond \(s\) the result equals
\(a-s+\tau\) since the slope-one term attains equality at \(s\).
Minimax on \([0,T]\), \(T\ge s\), gives
\(\max_z\{g(z)-T(q-z)_+\}\) by concavity of \(g\) and linearity in
\(\tau\). Let \(T\to\infty\) and use compactness to obtain
\eqref{eq:graw}. For example, when \(s=a\), setting \(y_0=0\)
annuls the first summand of \eqref{eq:ordered} since \(p(0)=a\).
Shifting the rest gives \(g(0)=r\max g\), whereas \(g(1)=0\)
and \(\max g>0\) by Proposition~\ref{prop:second}. Hence a maximizer
\(z_*\) lies in \((0,1)\). For each label law at mean three, almost
surely simultaneously over nonzero slopes, the raw power rate is
\(v_a(0)\) throughout \(0\le q\le z_*\). By continuity, substituting
\(g(q)\) for the maximum would fail even at small positive orders.
This reduction relates the optimized values after the geometric
estimates for both constructions.

\section{Weighted trees without regular branching}\label{sec:trees}

We next separate the effect of genealogy from the computation of
geometric conditional probabilities. For each \(n\) take a finite
rooted tree of height at most \(n\), with positive leaf weights
\(\pi_l\) summing to one and \(B=\max_l\log(1/\pi_l)\le Cn^d\),
\(d\ge1\). Leaves have prescribed symbols. Each edge carries an
independent random injection from a countable child alphabet into
the parent alphabet. Compose upwards. All laws, weights and the
tree may be specified randomly in advance. In that case all ordinary
probabilities and expectations below are conditional on the design,
with the stated independence conditional on it and the same polynomial
bound. No independence between rows is assumed. The comparison law
in each row uses that row's conditional probabilities, including when
the design is random.

Write \(\mu\) for the realized output distribution of a \(\pi\)-leaf.
For \(R\ge1\) put \(c(t)=\min(1,t)\). At leaf \(l\) place \(c(R\pi_l)\)
at its symbol. Recursively form \(h_v\) by adding the expected
pushforwards of the child vectors under their edge maps and applying
\(c\) entrywise. Let \(m_v=\|h_v\|_1\) and \(m=m_o\) at the root.
Let \(a_v\) be the weight below \(v\), \(p_v\) the ordinary symbol law
at \(v\) for a proportional descendant, and \(X_v\) that symbol on
one marked path with fresh maps. Define
\[
 S=\min_{v\text{ on the path}}-\log(a_v p_v(X_v)).
\]
The law of \(S\) averages over the path and maps at fixed design.
Write \(W_1\) for minimum mean absolute distance under coupling.

\begin{theorem}\label{th:irreg}
Almost surely eventually, with uniform errors over the displayed
parameters,
\begin{align}
 \log\sum_x c(R\mu(x))&=\log m(R)+O(\log(n+2)) &&(R\ge1),\label{eq:irr}\\
 \log\sum_{\mu(x)>0}\mu(x)^q
 &=\max_{1\le R\le e^B}\{\log m(R)-q\log R\}
           +O(\log(n+2)) &&(0\le q\le1),\label{eq:irrp}\\
 W_1\left(\sum_{\mu(x)>0}\mu(x)\delta_{-\log\mu(x)},\Law(S)\right)
 &=O(\log(n+2)).\label{eq:transport}
\end{align}
\end{theorem}
\begin{proof}
By injectivity a child vector after pushforward has entries at most
one. Hence \(m_v\) dominates every child total, and the realized
clipped count dominates each child's count with original leaf weights.
Both root totals are at least one by comparison with \(R=1\).
In fact the expected realized clipped vector at each vertex is
dominated entrywise by \(h_v\). Clipping the child entries before
adding and clipping again gives the same realized parent vector,
since the edge maps are injective and
\(c(\sum t_i)=c(\sum c(t_i))\) for nonnegative entries. Independence
of the incoming maps from the child vectors and Jensen's inequality
give the induction step. Markov suffices for the upper tail.

Consider a subtree, allowing a subset of children at its top, where
we recompute the top vector using just that subset. Write \(M\)
for this total. At each internal vertex the deterministic factor at a symbol
is its clipped entry divided by its pre-clipping entry, zero when the
denominator vanishes. Start each leaf with \(c(R\pi_l)\), using the
original weight even in a subcollection. Multiply by the factors
of its actual symbols at its strict ancestors up to the chosen top.
Let \(V\) sum
the resulting random weights, and \(D_x\) sum them by output. Then
\[
 \E V=M,\qquad \E\sum D_x^2\le(n+1)M,\qquad
 \E V^2\le(1+nM)M .
\]
The expected vectors are \(h_v\) by induction. For pairs, condition
on the first leaf's entire path and group partners by split vertex.
Drop the partner's factors strictly above the split. Fresh child maps
and subtrees, with the split factor included, supply expected partner
mass at most one at the specified symbol and at most \(M\) in total.
Distinct symbols there stay distinct above by injectivity. The diagonal
costs at most \(M\). Thus for \(M\ge1\), Paley--Zygmund and Markov
as in \eqref{eq:mom} give probability at least \(c_1/(n+1)\) of
a local count at least \(c_2 M/(n+1)^2\), using
\(V^2/(V+\sum D_x^2)\) as lower bound.

Fix a desired failure exponent \(A\ge3\), set \(L=n^{A+10}\),
and suppose \(m>L\), since otherwise the deterministic lower bound
one suffices. Vertices with \(m_v\ge m/L\) form a rooted subtree
containing no leaves of the original tree. If it has at least \(n^3\)
terminal vertices, their disjoint trials give failure probability
at most \(e^{-c_3 n^2}\). Otherwise this subtree has at most
\((n+1)n^3\) vertices. At each such vertex collect all children outside
the subtree and recompute the clipped total for this collection.
The sum of those totals dominates \(m\), by subadditivity recursively.
Some collection thus has \(M\ge m/((n+1)n^3)\).

Here \(V\) is a sum of independent child contributions, because the
top factor is a deterministic function of the arriving symbol.
Within each child every split has total less than \(m/L\). The same
pair bound within children gives
\(\Var V\le(1+nm/L)M\). Chebyshev at \(M/2\) costs \(O(n^5/L)\).
Markov applied to \(V+\sum D_x^2\) at \(n^{A+2}M\) costs
\(O(n^{-A-1})\). This proves a polynomial lower comparison with
failure \(O(n^{-A})\). Use a dyadic grid including the endpoints
\(1,e^B\) and \(A>d+2\). Both totals change by at most a factor two
upon doubling and stabilize past \(e^B\). Summability proves
\eqref{eq:irr}. Each \(R^{-q}\sum c(R\mu(x))\) is at most the power
sum, and each atom earns at least half its power at a grid point
just above its reciprocal. Summation over the grid gives \eqref{eq:irrp}.

\paragraph{Information.}
Let \(I=-\log\mu(X_o)\), and use brackets for averaging over the marked
leaf with all maps fixed. Evaluate \(S\) along this same path. Then
\[
 \langle e^{I-S}\rangle\le n+1,\qquad
 \E\langle e^{S-I}\rangle\le n+1 .
\]
For the first, bound the maximum defining \(e^{-S}\) by a sum.
At vertex \(v\) group leaves by symbol. Their weight in a group
is at most the corresponding root mass, leaving at most
\(\sum_x a_v p_v(x)=a_v\). For the second condition on the marked
line, including its maps. The expected root mass sharing its symbol
is bounded by the sum of \(a_v p_v(X_v)\) over possible splits,
including the leaf. Use independence off the path and injectivity
above the split. Markov, Borel--Cantelli and Jensen yield
\(\langle |I-S|\rangle=O(\log n)\) eventually.

Stop each path at its first vertex of weight at most \(n^{-K}\),
for \(K>5d+6\). Keep its \emph{parent} and all later vertices in the
minimum, calling this \(S'\). For a path missing the cut set \(S'=0\),
at cost at most \(K\log n\) by the leaf. On paths reaching the cut,
\(\E\langle e^{S'-S}\rangle\) restricted to those paths is polynomial.
Indeed for a retained parent \(u\) and earlier ancestor \(v\), bound
the ratio term by
\[
 \frac{a_v p_v(X_v)}{a_u p_u(X_u)} .
\]
At \(u\) the ordinary arriving subprobability of selected leaves is
dominated by \(a_u p_u\). Conditional on the intervening maps, summing
\(p_v\) over their injective image costs at most one. Thus each pair
costs at most \(a_v\), and there are at most \((n+1)^2 n^K\) pairs
since \(u\) has weight above the cutoff. Include one for retained
terms. Jensen and Markov again give logarithmic mean displacement,
both in expectation and almost surely eventually.

The empirical law of \(S'\) is a weighted sum of independent contributions
from the stopped subtrees \emph{including their incoming edges}, plus
deterministic zeros. Unit bin masses on \([0,B]\) have variance at
most \(n^{-K}\). Chebyshev at \(n^{-2d-2}\) and a union bound cost
\(O(n^{5d+4-K})\). Summability shows that all bin discrepancies from their means are
eventually at most this tolerance. Coupling within bins and moving
unmatched mass by at most \(B\) costs \(O(1)\). The triangle
inequality now gives \eqref{eq:transport}.
\end{proof}

The logarithmic order can occur. Prepend independent fair bits on a
full binary tree with equal weights. At \(R=2^n\) the recursion gives
\(m=2^n\) and \(S=n\log2\) identically. The probability \(u_j\)
of seeing a specified word satisfies \(u_0=1\) and
\(u_{j+1}=1-(1-u_j/2)^2\), hence \(u_j\le4/(j+4)\) by reciprocals.
At depth \(k=\lceil6\log_2 n\rceil\) the occupied fraction is at most
the average of \(2^k\) independent suffix fractions of mean \(u_{n-k}\).
Chebyshev at \(1/n\) is summable. Thus the support is eventually
\(O(2^n/n)\), giving errors at least \(\log n-O(1)\) in both count
and mean information.

For a fixed finite number of real additive coordinates on edges with
a rectangular output grid, round each contribution to a lattice of
spacing its final width divided by \(n+1\). Lattice translations are
injections. The rounded fine label and the original cell have polynomially
many possible partners in either direction. Refinement changes the
raw log powers by \(O(\log(n+2))\) and couples the surprises at that
mean cost by the conditional entropy bound. Thus the rounded recursion
and rounded ordinary path prediction apply also to the original grid
at the errors above. This observation by itself does not compute a
path limit for a mixed-base scalar.

\section{Controlled branching and recovery at fixed population}\label{sec:inv}

Consider separate rows with equal leaf weights, depth \(n\), and a
fixed number of children at each level, allowed to vary between
levels. In suffix order let \(R_n(j)\) be log descendants in the
last \(j\) levels, \(N=e^{R_n(n)}\), and \(I_n(j)=-\log p_v(X_v)\)
for the marked vertex at depth \(n-j\). Assume \(I_n(0)=0\).
Then \(\log N-S=\max_j(R_n(j)-I_n(j))\).

Let deterministic centers \(A_n(0)=0\) have increments in a fixed
interval \([c,C]\subset(0,\infty)\). For each Lipschitz profile
\(b(0)=0\) use
\begin{equation}\label{eq:design}
 R_n(j)=\log L\left\lfloor
        \frac{A_n(j)+\sqrt n\, b(j/n)}{\log L}\right\rfloor ,
 \qquad L\in\N,\quad \log L>C+1 .
\end{equation}
For all large \(n\) the integer increments are zero or one, so branching
is 1 or \(L\) in reverse level order. Equal \(b(1)\) gives equal
terminal populations. For a fixed endpoint its prescribed number of
\(L\)-branching levels lies in \([0,n]\) for all sufficiently large
\(n\). If a particular profile still has infeasible increments,
use any fixed ordering with that number of branching levels. For the
finitely many rows with infeasible endpoint, use one common reference
population across the probes. Each profile is changed only finitely
often.

For a related inversion of an expected maximum by one-sided
differentiation see Falk and Stupfler \cite[Proposition 2.15]{FS},
who use multiplicative parameters for nonnegative vectors. Here
additive perturbations must keep both endpoints fixed, and the
measure recovered by differentiation can be weighted.

\begin{theorem}\label{th:inverse}
Suppose that in every prescribed design the linearly interpolated
ordinary process \((A_n-I_n)/\sqrt n\) converges weakly in \(C[0,1]\)
to the \emph{same} law \(X\). If designs are random, the convergence
and any uniform integrability below are required for the conditional
laws along almost every sequence of designs, with a common limit law.
Put \(Z_b=\sup_t(X(t)+b(t))\).
For a fixed \(z>0\), almost surely
\begin{align*}
 \frac{\log N-H_1(\mu)}{\sqrt n}&\longrightarrow \E Z_b
       &&\text{if the process sup norms are uniformly integrable},\\
 \frac{\log N-H_{1-z/\sqrt n}(\mu)}{\sqrt n}
       &\longrightarrow -z^{-1}\log\E e^{-z Z_b}.
\end{align*}
One event works for countably many prescribed designs. For any
fixed terminal value \(b(1)=c_0\), the responses over Lipschitz
profiles with this endpoint determine the law of \(X\). Either the
first family under its integrability hypothesis or the second family
at just one \(z\) suffices. A countable choice of profiles is enough.
\end{theorem}
\begin{proof}
The transport estimate gives the particle-weighted law of log
multiplicity within \(O(\log n)\) in \(W_1\) of the ordinary maximum.
After scaling, rounding and interpolation have vanishing effect.
If \(X_o\) has law \(\mu\) with the maps fixed, let
\(D_n=(\log N+\log\mu(X_o))/\sqrt n\). Then \(D_n\ge0\) since a
positive atom contains at least one leaf. With brackets as in
Section~\ref{sec:trees},
\[
 \frac{\log N-H_1(\mu)}{\sqrt n}=\langle D_n\rangle,\qquad
 \frac{\log N-H_{1-z/\sqrt n}(\mu)}{\sqrt n}
       =-z^{-1}\log\langle e^{-zD_n}\rangle .
\]
The ordinary maximum also includes zero, so the Laplace test is
bounded Lipschitz on the relevant half-line. Weak convergence thus
suffices for the second limit. Uniform integrability of the ordinary
process sup norms gives convergence of the first moments for the first.

To recover the law, choose finitely many distinct interior times
\(t_i\) and thresholds \(a_i\). For a real shift \(u\) and large
integer \(K\) use
\[
 b(t)=\max\{-Kt,\ c_0-K(1-t),\ \max_i(u-a_i-K|t-t_i|)\}.
\]
Both endpoints are exact for sufficiently large \(K\). After the
row limit take \(K\to\infty\). By continuity on compact intervals the
probed maximum converges to
\[
 H+(W+u)_+,\qquad H=\max(0,X(1)+c_0),\quad
 Y=X-H,\quad W=\max_i(Y(t_i)-a_i).
\]
Indeed the maximum of a continuous function minus \(K|t-t_i|\)
decreases to its value at \(t_i\). Domination permits expectations
for the first response. Its left derivative at zero is \(\Prob(W>0)\),
so we know the lower orthants of \(Y\), including ties. Continuity
gives the value at zero and \(X=Y-Y(0)\).

For the second response exponentiate minus \(z\) times the cone limit
to obtain \(T(u)=\E e^{-zH-z(W+u)_+}\). Bounded one-sided difference
quotients give
\[
 T(0)+T'_-(0)/z=\E[e^{-zH}\one_{\{W\le0\}}].
\]
These orthants determine the finite weighted path measure, including
its total by increasing thresholds. Multiplying by \(e^{-zY(0)}\)
recovers the original law of \(Y\), since \(Y(0)=-H\). Rational
interior times, thresholds and shifts suffice by continuity of paths
and right continuity of distribution functions.
\end{proof}

This is identification from limiting responses. It gives no sample
size for estimating derivatives. Unbounded slopes across the probes
matter for general paths. At a fixed Lipschitz bound \(K\), any
portion of a path below \(-K-1\) can be changed while remaining
below that level without beating the starting value. Such examples
occur with deterministic Lipschitz limits \(x(0)=0\). Set
\(A_n(j)=3j\log2/2\) and choose uniform binary or quaternary letters
according as the increments of
\(\lfloor j/2-\sqrt n\,x(j/n)/\log2\rfloor\) are zero or one,
eventually the only possibilities. Prepending the letters gives
the required limit to uniform error \(O(n^{-1/2})\).

\subsection{A clock from the same carries}

Take the slow integer alone on the designed tree. Each edge adds its
shifted digit times its place value, an injection, and suffixes
can be read least significant first. With the notation of
Section~\ref{sec:mat}, \(A_n(j)=h_1 j\) gives the common limit
\[
 X(t)=\sqrt{p''(1)}\,B(t)
\]
for standard Brownian motion \(B\), with uniformly integrable sup
norms. Here is a direct verification. On the ordinary path, start
the filter at \(e_0\). The next trit has probabilities \(u_i(x)\)
and updates to \(F_i x\). The log probability of the emitted word
is the sum of these log transition probabilities. The difference
from the full log probability at step \(j\) is the log conditional
probability of the terminal carry. Its absolute value has tail at
most \(8e^{-t}\) above \(t\), so its maximum over \(j\le n\) is
\(O(\log(n+2))\) in second norm.

For disjoint consecutive macroscopic increments of emitted log
probability, the joint characteristic function after centering by
\(p'(1)\) per step and scaling by \(\sqrt n\) is obtained by composing
the operators
\[
 e^{-i\theta l p'(1)/\sqrt n}\cT_{1+i\theta/\sqrt n}^{\,l}
\]
in successive block lengths \(l\), applying to \(\one\) at \(e_0\).
The spectral expansion in Proposition~\ref{prop:analytic} gives
the factors \(\exp(-\theta^2 p''(1)l/(2n))\) up to \(o(1)\) for
positive limiting lengths \(l/n\), since the leading projections
converge to the same projection fixing \(\one\) at 1. Thus the
finite-dimensional limits have independent Brownian increments.
For tightness, normalize \(H_1=\one\) in that proof. Differentiating
the transition normalization once shows
\(\log u_i(x)-p'(1)+U(F_i x)-U(x)\) are bounded martingale
differences. Their partial sums differ from the centered log
probabilities by a bounded telescoping term. Fourth moments of sums
of \(l\) differences are \(O(l^2)\) by the expansion in
Lemma~\ref{lem:six} at order four. The interpolated scaled sums
therefore satisfy the fourth-moment tightness criterion (on a single
mesh interval use linear interpolation), and the maximal second-moment
inequality gives uniform integrability. This proves the claimed
clock for the carried coordinate.

More generally if the common limit is \(B(v(t))\) for a continuous
strictly increasing variance function starting at zero, even an
arbitrarily small positive Lipschitz budget suffices at terminal
value zero for the Shannon responses under the uniform integrability
hypothesis. Reflection gives \(\E Z_0=\sqrt{2v(1)/\pi}\). In a Lipschitz
direction \(f\) vanishing at the endpoints the derivative of the
Shannon response at zero is \(\E f(T)\), where \(T\) is the almost
surely unique time of the maximum. This follows by squeezing the
difference quotient between evaluations at the two maximizing times
and using compactness and uniqueness. The arcsine law gives no endpoint
atoms and
\[
 v(t)=v(1)\sin^2\!\left(\tfrac{\pi}{2}\Prob(T\le t)\right).
\]
At endpoint \(c_0\) and bound \(K>|c_0|\) the unique minimizing and
maximizing profiles for either response are respectively
\(\max(-Kt,c_0-K(1-t))\) and \(\min(Kt,c_0+K(1-t))\).
They bound every admissible profile pointwise. Strictness follows
from full support of time-changed Brownian motion on continuous
paths starting at zero, by placing a tall peak inside an interval
of strict difference and using a small uniform neighborhood.

\subsection{Power sums with changes of branching rate}

Here is a related calculation for the same slow integer, observed
exactly. For the homogeneous symbolic case compare the projected
cascade spectrum in \cite[Theorem 3.6]{BFproj}. For independent
labels on a full \(L\)-ary tree, \(L\ge2\), one can use a column
for each child and entry \(1/L\) in the row of its label, padding
with zeros to a square matrix. Its total weight is identically one,
so the row projection records precisely the empirical distribution
on words. With carries one must also
control the cost of joining successive block outputs.

\begin{proposition}
Use the same independent slow labels on every edge, with a fixed
copy law. Suppose all vertices on a given level have the same
prescribed number of children in \([1,L]\) and \(\log N=R_n(n)\).
In suffix order let there be \(b\) successive intervals with length
fractions tending to \(\lambda_i>0\) and log growth rates \(s_i\),
in the sense that \(R_n(j)\) differs uniformly by \(o(n)\) from the
piecewise linear sum with these slopes starting at zero. For the
empirical law \(\mu\) of the slow integer and \(\beta=1-q\),
\(0\le q\le1\), almost surely
\[
 \lim_n\frac1n\log\sum_{\mu(x)>0}\mu(x)^q
 =\beta\sum_{i=1}^b\lambda_i s_i+
 \min_{\beta\ge t_1\ge\cdots\ge t_b\ge0}
       \sum_{i=1}^b\lambda_i\{p(1-t_i)-s_i t_i\}.
\]
\end{proposition}
\begin{proof}
Split the intervals into blocks of length \(k=\lceil n^{1/3}\rceil\)
and remainders, in suffix order. Write \(l_j,g_j,I_j\) for block
length, log growth and ordinary surprise of the block integer.
First retain the list of block integers. The joins have multiplicity
at most eight each, so with \(m\) blocks this costs at most
\(\beta m\log8\) in raw log powers. The list uses injective translations
in the respective entries. In Theorem~\ref{th:irreg} omit clipping
strictly inside each block. This increases the root total by at most
\(L^k\) \emph{once}. Every relaxed entry is at most \(L^k\) by the
distance from the last clipping. After division by \(L^k\) it is
at most one and bounded inductively by the ordinary clipped entry.

Put \(d_j=g_j-I_j,\ M(d)=\max_{i\ge0}\sum_{j\le i}d_j\), including
zero. Between boundaries the recursion is linear. At a boundary
it multiplies the current entry by \(e^{d_j}\) for the appended
block outcome and clips at one. This follows by summing expectations
over the descendant paths with identical lower vectors.
Indeed for a prescribed list put \(x=R/N\in[1/N,1]\),
\(S_i=\sum_{j\le i}d_j\), and let \(a_i\) denote its entry through
block \(i\). Then
\[
 a_0=x,\qquad a_i=\min(1,e^{d_i}a_{i-1}),\qquad
 e^{-S_i}a_i=\min(x,e^{-S_1},\ldots,e^{-S_i}).
\]
As \(e^{S_m}\) is \(N\) times the ordinary probability of the list,
summing gives the relaxed total \(N\E\min(x,e^{-M(d)})\).
Since \(0\le M(d)\le\log N\), the
pointwise maximum of \(x^{-q}\min(x,e^{-M(d)})\) for \(1/N\le x\le1\)
is \(e^{-\beta M(d)}\). In a dyadic grid including both endpoints,
the point just above \(e^{-M(d)}\) earns at least half this maximum.
Summing over the grid before taking expectation costs at most its
cardinality, \(O(n+1)\), relative to the best single expected value.
It remains to evaluate \(\log\E e^{-\beta M(d)}\), in addition to
\(\beta\log N\).

Let \(\Theta=\{\beta\ge\theta_1\ge\cdots\ge\theta_m\ge0\}\).
Then \(\beta M(d)=\max_{\theta\in\Theta}\theta\cdot d\).
An upper bound is \(\min_{\theta\in\Theta}f(\theta)\) where
\[
 f(\theta)=\log\E e^{-\theta\cdot d}
   =\sum_j\{l_j\phi_{l_j}(1-\theta_j)-\theta_j g_j\}.
\]
Tilt by \(e^{-\theta\cdot d-f(\theta)}\) at a minimizer. Blocks
remain independent and the first-order condition gives
\(\theta\cdot\E_*d=\beta M(\E_*d)\). Changing back and applying Jensen
gives the lower bound
\(f(\theta)-\beta\,\E_*\max_i|\sum_{j\le i}(d_j-\E_*d_j)|\).
The error is \(O((\sum l_j^2)^{1/2})\) by bounded surprise per letter
and the maximal inequality. Replace \(\phi_{l_j}\) by \(p\) at
total cost \(O(m)\) by \eqref{eq:phi}. Replacing \(g_j\) by length
times interval slope costs \(o(n)\) by summation by parts and the
bounded variation of \(\theta\). Within each interval convexity now
permits replacing the multipliers by their length-weighted mean,
preserving order. All errors are sublinear, proving the formula.
\end{proof}

\paragraph{AI disclosure.}
This contribution contains a mix of human-written and AI-generated text.
Mark Gladden directed the research at EQP AI, selected the problems,
substantially developed performant research and validation methods, and
oversaw the work. Astra 6.3 and generative AI assisted with mathematical
derivations, literature analysis, critique, and manuscript preparation. The
results are presented with written proofs. No human proof verification or
formalization is claimed.

\end{document}